\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array}
\usepackage[textwidth=155mm,textheight=237mm,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Limits of Coupled Flattenings and Polynomial Certificates for the Permanent},
  pdfauthor={Rongyu Xu},
  pdfdisplaydoctitle=true
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}{Example}
\newtheorem{remark}{Remark}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Stab}{Stab}

\DeclareMathOperator{\perm}{perm}
\DeclareMathOperator{\chow}{ChowRank}

\newcommand{\bchow}{\underline{\operatorname{ChowRank}}}
\newcommand{\bwr}{\underline{\operatorname{WR}}}
\newcommand{\br}{\underline{R}}
\newcommand{\KK}{\overline{K}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\AAf}{\mathbb{A}}

\newcommand{\OO}{\mathcal{O}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\PPc}{\mathcal{P}}
\newcommand{\JJ}{\mathcal{J}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\CCc}{\mathcal{C}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf{1}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=3pt}
\begin{document}

\begin{center}
{\LARGE\bfseries Limits of Coupled Flattenings and Polynomial Certificates\\[3pt]
for the Permanent\par}
\medskip
{\large Rongyu Xu\par}
\smallskip
{\small Johns Hopkins University \textperiodcentered{} \texttt{rxu37@jh.edu} \textperiodcentered{} ORCID: \href{https://orcid.org/0009-0000-1463-0386}{0009-0000-1463-0386}\par}
\smallskip
{\small 16 December 2026 \textperiodcentered{} License: \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\end{center}

\begin{abstract}
Let \(K\) be a field of characteristic zero, let \(P_n=\operatorname{perm}_n\)
be the \(n\times n\) permanent, and let \(T_n\) be the associated \(n\times n\)
permanent tensor. Glynn's formula gives the Chow rank upper bound
\(\operatorname{ChowRank}_K(P_n)\le 2^{n-1}\), whereas middle-layer
catalecticants yield only \(\binom{n}{\lfloor n/2\rfloor}\). We
prove four limitations on global algebraic lower-bound methods for \(P_n\).
First, every Zariski-closed certificate proving
\(\operatorname{ChowRank}_K(P_n)\ge 2^{n-1}\) transfers via the
column-separated embedding to force the border tensor rank
equality \(\underline{R}(T_n)=2^{n-1}\). Second, the supremum of linear flattening rank
quotients coincides across seven equivariance classes from non-equivariant to
polynomial maps equivariant under invertible linear changes of variables, yet
free-endpoint flattenings of bandwidth \(a\le n-3\) lie strictly below
\(2^{n-1}\), and common-twist Young flattenings of box budget at most
\(n^2/1024\) have rank quotient at most \(2^{n-1}-2^{n/10}\) for \(n\ge 128\).
Third, for any \(m\)-product candidate, every polynomial refutation in all
\(m\) first-order parent gradients requires degree at least \(3m\) and at least
\(4^m\) multidegree blocks (\(n\ge 3\)). Fourth, a Smith-factor jump formula
gives a sharp vanishing criterion for flat-limit preservation and explicit
degeneration curves exhibit failures across four increment types.
\end{abstract}



\section{Introduction}

\subsection{The permanent Chow rank gap and four structural limits}

Write \(X=(x_{ij})_{0\le i,j<n}\) for an \(n\times n\) matrix of commuting
indeterminates over a field \(K\) of characteristic zero, and let
\(V=\Span_K\{x_{ij}\}\) be the \(N:=n^2\)-dimensional space of homogeneous
linear forms. An \emph{ordinary product} (or \emph{split form}) of degree \(n\)
is a product \(F=\prod_{u=0}^{n-1}L_u\in S^n V\) of \(n\) arbitrary linear
forms \(L_u\in V\), with no restriction on row or column mixing, repeated
factors, linear dependence, or proportionality. Since scalar weights can be
absorbed into \(L_0\), the \emph{ordinary exact Chow rank} \(\chow_K(F)\) is
the smallest integer \(m\ge 0\) such that \(F\) equals a sum of \(m\) ordinary
products over \(K\).

For the \(n\times n\) permanent
\[
  P_n = \perm_n(X) = \sum_{\sigma\in S_n}\prod_{j=0}^{n-1} x_{\sigma(j),j}
  \in S^n V,
\]
Glynn's signed polarization~\cite{Glynn} expresses \(P_n\) over every field in
which \(2\) is invertible as a sum of \(G_n:=2^{n-1}\) column-pure products:
\begin{equation}\label{eq:glynn}
  P_n = \frac{1}{2^{n-1}}
  \sum_{\eps\in\{1\}\times\{\pm 1\}^{n-1}}
  \left(\prod_{i=1}^{n-1}\eps_i\right)
  \prod_{j=0}^{n-1}\left(\sum_{i=0}^{n-1}\eps_i x_{ij}\right).
\end{equation}
Thus \(\chow_K(P_n)\le 2^{n-1}\) for all \(n\ge 2\). Classical
partial-derivative catalecticants yield only the central binomial lower bound
\(\chow_K(P_n)\ge\binom{n}{\lfloor n/2\rfloor}\), which falls short of
\(2^{n-1}\) by a factor asymptotic to \(\sqrt{\pi n/8}\) (standing at \(6<8\)
at \(n=4\) and \(10<16\) at \(n=5\)). Determining whether
\(\chow_K(P_n)=2^{n-1}\) holds unconditionally for all \(n\ge 2\) connects
secant geometry of Chow
varieties~\cite{GuanChow,IltenSuss,IltenTeitler,LandsbergBook} with depth-three
arithmetic circuit complexity~\cite{EGOW,ELSW,GMOW,NisanWigderson}.

Why do global algebraic lower-bound methods that inspect all summands
simultaneously still run into quantifiable ceilings or complexity thresholds?
This paper investigates four distinct mechanisms:
\begin{enumerate}[label=\textup{\arabic*.}]
  \item \emph{Zariski-closed transfer} (Section~\ref{sec:closed}). Every
  Zariski-closed certificate on \(S^n V\) certifying \(\chow_K(P_n)\ge m+1\)
  must satisfy \(m<\bchow(P_n)\le\br(T_n)\), where \(T_n\) is the
  column-separated permanent tensor (Theorem~\ref{thm:closed}). Proving
  \(\chow_K(P_n)=2^{n-1}\) by closed methods therefore implies the border
  tensor rank equality \(\br(T_n)=2^{n-1}\) as a necessary consequence.
  \item \emph{Coupled linear and Young flattenings}
  (Section~\ref{sec:flattening}). Across seven symmetry classes ranging from
  arbitrary non-equivariant linear maps to polynomial \(GL(V)\)-equivariant
  maps, the supremum of rank quotients \(Q(M)=\rk M(P_n)/\max_F\rk M(F)\) is
  identical and persists even after pruning all diagrams of bounded box count
  (Theorem~\ref{thm:equiv}). Nevertheless, any free-endpoint flattening of
  bandwidth \(a\le n-3\) is bounded by two-sided character orthogonality to at
  most \(2^{n-1}-1\) (Theorem~\ref{thm:bandwidth}, giving at most \(792\) at
  \(n=11,a=2\)), and any common-twist \(GL(V)\)-equivariant Young flattening
  with auxiliary box budget \(h_{\mathrm{box}}\le n^2/1024\) suffers an
  exponential deficit \(Q(M)\le 2^{n-1}-2^{n/10}\) for all \(n\ge 128\)
  (Theorem~\ref{thm:young}). Appendix~\ref{app:witnesses} calibrates these
  bounds with two explicit coupled witnesses: Proposition~\ref{prop:koszulbridge}
  surpasses the central-layer unprojected one-sided Koszul benchmark \(U_1(n)\)
  at bandwidth \(1\), and Proposition~\ref{prop:cellbridge} surpasses the
  central catalecticant \(C\) at bandwidth \(2\).
  \item \emph{All-parent gradient polynomial certificates}
  (Section~\ref{sec:gradient}). Suppose a polynomial multiplier
  \(Q(p_1,\dots,p_m)\) in the first-order gradients \(p_i=\nabla f_i\) of all
  \(m\) candidate summands certifies
  \(1=\langle Q(p_1,\dots,p_m),\sum_{i=1}^m p_i-\nabla P_n\rangle\) on a
  nonempty Zariski open set. Because the single-product cone satisfies no
  nonzero homogeneous polynomial equation of degree \(\le 3\) for \(n\ge 3\)
  (Lemma~\ref{lem:cubic}), evaluation in a truncated Artinian ring forces
  \(\deg Q\ge 3m\) and at least \(4^m\) nonzero multi-parent homogeneous blocks
  (Theorem~\ref{thm:gradient}), excluding low-degree polynomial refutations
  without denominators.
  \item \emph{Flat-limit transfer breakdown} (Section~\ref{sec:flat}). Positive
  non-closed lower bounds for exact Chow rank rely on true-quotient ideal
  increments along an exact decomposition. We prove an exact Smith-factor jump
  formula under batchwise Grassmann saturation (Theorem~\ref{thm:smith}) and
  construct two explicit all-\(n\) degeneration curves (Theorem~\ref{thm:curves})
  exhibiting all-order failures of submodularity (\(n\ge 4\)), cross-degree
  multiplication (\(n\ge 5\), \(1\le j\le n-4\)), central-layer reverse
  orthogonality (\(n\ge 5\)), and central capacity (\(n\ge 4\)) on flat limits.
\end{enumerate}

\subsection{Concrete small-order calibration (\texorpdfstring{\(n=3,4,5\)}{n=3,4,5})}

Before developing the general proofs, small orders make the ceilings concrete:
\begin{itemize}
  \item \emph{Bandwidth ceilings.} In Theorem~\ref{thm:bandwidth},
  \(U(n,a)=\max_{0\le k\le n-a}\sum_{i=k-1}^{k+a}\binom{n-1}{i}\) recovers the
  central catalecticant at \(a=0\) (\(U(4,0)=6<8\), \(U(5,0)=10<16\)), while
  one-sided exterior couplings (\(a=1\)) stop at \(U(4,1)=7<8\) and
  \(U(5,1)=14<16\), and even bandwidth \(a=n-3\) stalls at
  \(U(5,2)=15<16\) (and \(U(11,1)=672\), \(U(11,2)=792\), \(U(11,3)=912\)
  against \(G_{11}=1024\)).
  \item \emph{Polynomial gradient certificates.} At \(n=3\) and \(m=3\)
  (just below \(\chow_K(P_3)=4\)), Lemma~\ref{lem:cubic} rules out cubic
  equations on \(\mathrm{Ch}_1^0\), and Theorem~\ref{thm:gradient} forces every
  all-parent polynomial refutation in the three gradients
  \((\nabla f_1,\nabla f_2,\nabla f_3)\) to have degree at least \(3m=9\) and
  at least \(4^3=64\) nonzero multidegree blocks
  (compare Example~\ref{ex:sharp-n3m1} at \(m=1\)).
  \item \emph{Closed-method transfer.} By Theorem~\ref{thm:closed}, any
  Zariski-closed certificate proving the lower bound
  \(\chow_K(P_n)\ge 2^{n-1}\) automatically forces the border tensor rank
  equality \(\br(T_n)=2^{n-1}\), linking every closed Chow-rank method directly
  to the secant geometry of the Segre variety.
\end{itemize}

\subsection{Organization of the paper and quick notation guide}

The four main sections are logically modular: Section~\ref{sec:closed} sets the
closed-transfer baseline (Theorem~\ref{thm:closed}), Section~\ref{sec:flattening}
analyzes equivariance collapse and coupled linear/Young flattenings
(Theorems~\ref{thm:equiv}--\ref{thm:young}), Section~\ref{sec:gradient} proves
the cubic faithfulness lemma and all-parent gradient certificate barrier
(Lemma~\ref{lem:cubic} and Theorem~\ref{thm:gradient}), and
Section~\ref{sec:flat} isolates why non-closed true-quotient arguments do not
automatically pass to flat limits (Theorems~\ref{thm:smith}
and~\ref{thm:curves}). Section~\ref{sec:verification} summarizes the formal
verification scope and open problems, and Appendix~\ref{app:witnesses} records
explicit coupled flattening witnesses calibrating the bandwidth bounds.

\paragraph{Relation to companion manuscripts.}
Companion work establishes \(\chow_K(P_n)=2^{n-1}\) for \(3\le n\le 10\) in
\cite{CompanionP310}, the qualitative exact equality and uniqueness (up to
shared row rescaling, row/column transposition, summand permutation, and
individual factor rescaling) for all
sufficiently large \(n\ge N_M\) (uniform in \(K\)) in~\cite{CompanionLargeN},
explicit tower-free all-order bounds \(m/G_n>1-7.68/\sqrt{n}\) and
\(m/G_n>0.75019\) for \(n\ge 200\) in~\cite{CompanionAllN}, the border rank
equalities \(\bchow(P_4)=\br(T_4)=8\) and
\(\bchow(P_5)=\br(T_5)=16\) in~\cite{CompanionBorder}, and a
separate non-polynomial local-multiplier barrier (for arbitrary functions
inspecting strictly fewer than \(m\) summands) in~\cite{CompanionLocal}. The
earliest open finite order for ordinary exact Chow rank remains \(n=11\)
(currently bracketed in \([948,1024]\)), while border Chow rank and border
tensor rank remain open from \(n=6\) onward.

\paragraph{Notation and conventions.}
Throughout, \(K\) is a field of characteristic zero with algebraic closure
\(\KK\), matrix rows and columns are indexed by \(\{0,1,\dots,n-1\}\) with
\(n\ge 2\), and \(N:=n^2\). Write \(V=\Span_K\{x_{ij}\}\cong K^{n\times n}\),
\(A=\Sym(V)=K[x_{ij}]=\bigoplus_{s\ge 0}S^s V\), and
\(D=\Sym(V^*)=K[\partial_{ij}]=\bigoplus_{s\ge 0}D_s\) acting on \(A\) by
\(\partial_{ij}(x_{ab})=\delta_{ia}\delta_{jb}\). The apolar pairing
\(\langle f,F\rangle:=(fF)(0)\) between \(D_s\) and \(S^s V\) is perfect. For
\(F\in S^n V\), let \(\Ann(F)=\{f\in D : fF=0\}\) and let
\(W_s(F):=D_{n-s}(F)\subseteq S^s V\) be the space of \((n-s)\)-th order
partial derivatives of \(F\), of dimension
\(\dim_K(D/\Ann(F))_s=\dim_K(D/\Ann(F))_{n-s}\). Set
\begin{align*}
  G_n &:= 2^{n-1}, & C_k &:= \binom{n}{k}, & r &:= \lfloor n/2\rfloor, \\
  h &:= n-r = \lceil n/2\rceil, & C &:= C_r = \binom{n}{\lfloor n/2\rfloor}, & B_i &:= \binom{n-1}{i},
\end{align*}
with \(\binom{a}{b}=0\) whenever \(b<0\) or \(b>a\).

Inside \(S^n(V_{\KK})\), let \(\mathrm{Ch}_m^0\) be the set of forms
expressible over \(\KK\) as a sum of at most \(m\) ordinary products, and let
\(\mathrm{Ch}_m=\overline{\mathrm{Ch}_m^0}\) be its Zariski closure. Because
the parametrization map and \(P_n\) are defined over \(\QQ\), the
\emph{geometric border Chow rank}
\(\bchow(P_n):=\min\{m\ge 0 : P_n\in\mathrm{Ch}_m\}\) depends only on \(n\)
across all characteristic-zero fields \(K\) and satisfies
\(\chow_K(P_n)\ge\chow_{\KK}(P_n)\ge\bchow(P_n)\). Let
\(e_0,\dots,e_{n-1}\) be the standard basis of \(K^n\), let
\(T_n:=\sum_{\sigma\in S_n}e_{\sigma(0)}\otimes\cdots\otimes e_{\sigma(n-1)}\in(K^n)^{\otimes n}\)
be the permanent tensor with border tensor rank \(\br(T_n)\), and let
\(m_n:=z_0\cdots z_{n-1}\in S^n(K^n)\) be the square-free monomial with border
Waring rank \(\bwr(m_n)\). Table~\ref{tab:p4-notation} collects the main
symbols for quick reference.

\begin{table}[ht]
\centering
\caption{Quick reference for recurring notation.}\label{tab:p4-notation}
\medskip
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{95mm}@{}}
\toprule
Symbol & Meaning \\
\midrule
\(V=\Span_K\{x_{ij}\}\), \(N=n^2\) & Space of linear forms on \(n\times n\) matrices (\(A=\Sym(V)\), \(D=\Sym(V^*)\)) \\
\(P_n\), \(T_n\), \(m_n\) & \(n\times n\) permanent, permanent tensor, and square-free monomial \(z_0\cdots z_{n-1}\) \\
\(\mathrm{Ch}_m^0\), \(\mathrm{Ch}_m=\overline{\mathrm{Ch}_m^0}\) & Sums of \(\le m\) ordinary products and their Zariski closure \\
\(\chow_K\), \(\bchow\), \(\br\), \(\bwr\) & Exact Chow rank, border Chow rank, border tensor rank, and border Waring rank \\
\(G_n\), \(C_k\), \(C\), \(B_i\) & \(2^{n-1}\), \(\binom{n}{k}\), \(\binom{n}{\lfloor n/2\rfloor}\), and \(\binom{n-1}{i}\) \\
\(W_s(F)=D_{n-s}(F)\) & Space of \((n-s)\)-th order partial derivatives of \(F\) \\
\(Q(M)\), \(U(n,a)\), \(h_{\mathrm{box}}\) & Flattening rank quotient, bandwidth-\(a\) ceiling, and Young-flattening box budget \\
\bottomrule
\end{tabular}
\end{table}

\section{Closed-Method Transfer to Border Tensor Rank}\label{sec:closed}

\begin{definition}[Closed certificate]\label{def:closed}
Let \(m\ge 0\). A \emph{level-\(m\) closed certificate} against \(P_n\) is a
finite family of polynomials \(\Phi_1,\dots,\Phi_s\in\KK[S^n(V_{\KK})]\) such
that \(\Phi_1,\dots,\Phi_s\) vanish identically on \(\mathrm{Ch}_m^0\) while
\(\Phi_j(P_n)\neq 0\) for at least one \(j\in\{1,\dots,s\}\).
\end{definition}

Every linear rank method yields a closed certificate in the sense of
Definition~\ref{def:closed}: if \(M:S^n V\to\Hom_K(E_1,E_2)\) is linear with
\(R=\max_{F\in\mathrm{Ch}_1^0}\rk M(F)\) and \(\rk M(P_n)>mR\), then the
\((mR+1)\times(mR+1)\) minors of \(M(-)\) vanish on \(\mathrm{Ch}_m^0\) and
not all vanish at \(P_n\). This encompasses catalecticants, Koszul and Young
flattenings~\cite{Farnsworth,GuanFlattening,LandsbergOttaviani}, shifted
partial derivatives~\cite{ELSW}, all block-coupled operators in
Section~\ref{sec:flattening}, equations of Chow secant
varieties~\cite{GuanChow}, and border apolarity~\cite{BuczynskaBuczynski}.
(By contrast, an individual one-parameter degeneration over a discrete
valuation ring does not by itself constitute a closed certificate unless its
obstruction is uniform over all points of the closure.)

\begin{theorem}[Closed-method transfer]\label{thm:closed}
For every integer \(n\ge 2\) and every field \(K\) of characteristic zero:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item A level-\(m\) closed certificate against \(P_n\) exists if and only if
  \(m<\bchow(P_n)\). Consequently, closed certificates can prove at most
  \(\chow_K(P_n)\ge\bchow(P_n)\).
  \item The column-separated linear map \(\Theta:(K^n)^{\otimes n}\to S^n V\)
  defined on pure tensors by
  \begin{equation}\label{eq:theta}
    \Theta(a^{(0)}\otimes\cdots\otimes a^{(n-1)})
    := \prod_{j=0}^{n-1}\left(\sum_{i=0}^{n-1} a^{(j)}_i x_{ij}\right)
  \end{equation}
  is injective, sends \(T_n\) to \(P_n\), and sends decomposable tensors into
  \(\mathrm{Ch}_1^0\), yielding the border-rank chain
  \begin{equation}
    \bchow(P_n) \le \br(T_n) \le \bwr(m_n) = 2^{n-1}.
  \end{equation}
  \item If a level-\((2^{n-1}-1)\) closed certificate exists at order \(n\),
  then necessarily \(\bchow(P_n)=\br(T_n)=2^{n-1}\).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), if \(P_n\notin\mathrm{Ch}_m\), any finite generating set of the
vanishing ideal of \(\mathrm{Ch}_m\) in \(\KK[S^n(V_{\KK})]\) is a level-\(m\)
closed certificate. Conversely, the common zero locus of a level-\(m\) closed
certificate is Zariski closed, contains \(\mathrm{Ch}_m^0\), and hence contains
\(\mathrm{Ch}_m\); since it excludes \(P_n\), we have \(m<\bchow(P_n)\).

For~(2), multilinear extension of~\eqref{eq:theta} sends the basis tensors
\(e_{i_0}\otimes\cdots\otimes e_{i_{n-1}}\) to the \(n^n\) distinct
column-transversal monomials \(\prod_{j=0}^{n-1}x_{i_j,j}\in S^n V\), so
\(\Theta\) is injective and \(\Theta(T_n)=P_n\). Linearity yields
\(\Theta(\sigma_m^0(\mathrm{Seg}))\subseteq\mathrm{Ch}_m^0\), where
\(\sigma_m^0(\mathrm{Seg})\) is the locus of tensors of rank at most \(m\); by
Zariski continuity of \(\Theta_{\KK}\),
\(\Theta_{\KK}(\overline{\sigma_m^0(\mathrm{Seg})})\subseteq\mathrm{Ch}_m\),
giving \(\bchow(P_n)\le\br(T_n)\). Under the standard symmetrization embedding
\(S^n(K^n)\hookrightarrow(K^n)^{\otimes n}\), the monomial \(m_n\) corresponds
to \(T_n/n!\), and every symmetric rank-one tensor \(\alpha^{\otimes n}\) is
decomposable, giving \(\br(T_n)\le\bwr(m_n)\). Glynn's
formula~\eqref{eq:glynn} (or Fischer's polarization identity~\cite{Fischer})
gives \(\bwr(m_n)\le 2^{n-1}\), while Han~\cite[Theorem~A]{HanMonomial} proves
\(\bwr(m_n)=2^{n-1}\) (upgrading the exact Waring result of Carlini,
Catalisano, and Geramita~\cite{CarliniCatalisanoGeramita}). Part~(3) follows
immediately from~(1) and~(2).
\end{proof}

\begin{remark}[Direction of transfer and current border status]
Theorem~\ref{thm:closed}(3) is a necessary transfer condition, not an
unconditional disproof of closed methods. Indeed, the border equality
\(\bchow(P_n)=\br(T_n)=2^{n-1}\) holds for \(n=2\), \(n=3\)
(\cite{IltenTeitler,DerksenMakam}), and \(n=4,5\) (\cite{CompanionBorder}, matching
\(\br(T_4)=8\) in~\cite{HanJuKim} and ordinary \(R(T_5)=16\) in~\cite{HanSong}; compare also Liu's November~2026
tensor-only preprint~\cite{LiuBorderFive}, which we have not independently
verified). Note, however, that the inequality \(\bchow(P_n)\le\br(T_n)\) runs
in one direction only: lower bounds on \(\br(T_n)\) do not imply lower bounds
on \(\bchow(P_n)\), and for \(n\ge 6\) both \(\bchow(P_n)\) and \(\br(T_n)\)
remain open (\(29\le\br(T_6)\le 32\) and
\(55\le\br(T_7)\le 64\)~\cite{HanJuKim}).
\end{remark}

\section{Equivariance Reduction and Coupled Flattening Barriers}\label{sec:flattening}

For finite-dimensional \(K\)-vector spaces \(E_1,E_2\) and a nonzero
\(K\)-linear map \(M:S^n V\to\Hom_K(E_1,E_2)\), define
\[
  d(M) := \rk_K M(P_n),\qquad
  R(M) := \max_{v_0,\dots,v_{n-1}\in V}\rk_K M\!\left(\prod_{j=0}^{n-1}v_j\right),
  \qquad Q(M) := \frac{d(M)}{R(M)}.
\]
Since split forms span \(S^n V\) in characteristic zero, \(R(M)>0\), and
\(R(M)\) is attained on a nonempty Zariski open subset (defined over \(K\)) of
linearly independent frames in \(V^n\) and is invariant under field extensions.
Subadditivity of rank and~\eqref{eq:glynn} give
\(\lceil Q(M)\rceil\le\bchow(P_n)\le\br(T_n)\le G_n\), so certifying
\(\chow_K(P_n)=2^{n-1}\) via a single linear flattening requires
\(Q(M)>2^{n-1}-1\).

\subsection{Equality of rank-quotient suprema across seven symmetry classes}

For any algebraic subgroup \(H\subseteq GL(V)\), let \(\CCc_H\) be the class of
all nonzero \(K\)-linear maps \(M:S^n V\to\Hom_K(E_1,E_2)\) where \(E_1,E_2\)
carry arbitrary finite-dimensional rational representations \(\rho_1,\rho_2\)
of \(H\) satisfying
\(M(h\cdot F)=\rho_2(h)\circ M(F)\circ\rho_1(h)^{-1}\) for all \(h\in H(K)\)
and \(F\in S^n V\). Write \(\CCc_{\mathrm{all}}\) for all nonzero
\(K\)-linear maps without symmetry requirements, \(\CCc_{\mathrm{rat}\text{-}GL}\)
for \(\CCc_{GL(V)}\), and
\(\CCc_{\mathrm{poly}\text{-}GL}\subseteq\CCc_{\mathrm{rat}\text{-}GL}\) for
those whose representations extend to polynomial representations of
\(\End(V)\). Inside \(GL(V)\) consider the target-stabilizing finite group
\(\Gamma=(S_n\times S_n)\rtimes\ZZ_2\), the row/column scaling torus
\(T_{\mathrm{rc}}\), the full entrywise torus
\(T_{\mathrm{grid}}=(K^\times)^{n^2}\), and \(T_{\mathrm{rc}}\rtimes\Gamma\).

\begin{theorem}[Seven-class equivariance reduction and deep-diagram persistence]\label{thm:equiv}
Fix an integer \(n\ge 2\) and a field \(K\) of characteristic zero.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The supremum \(\sup Q(M)\) takes the exact same value across all seven
  classes
  \[
    \CCc_{\mathrm{all}},\quad \CCc_\Gamma,\quad \CCc_{T_{\mathrm{rc}}},\quad
    \CCc_{T_{\mathrm{grid}}},\quad \CCc_{T_{\mathrm{rc}}\rtimes\Gamma},\quad
    \CCc_{\mathrm{poly}\text{-}GL},\quad \CCc_{\mathrm{rat}\text{-}GL}.
  \]
  In particular, for any real threshold \(\theta\), one class contains an
  operator with \(Q(M)>\theta\) if and only if all seven classes do. For
  \(\Gamma\subseteq\Stab(P_n)\), direct-sum symmetrization
  \(\widetilde{M}(F):=\bigoplus_{\gamma\in\Gamma}M(\gamma\cdot F)\) preserves
  exact equality \(Q(\widetilde{M})=Q(M)\).
  \item Given any integer \(H_0\ge 0\), let
  \(\CCc_{\mathrm{deep}}(H_0)\subseteq\CCc_{\mathrm{poly}\text{-}GL}\) be
  the subclass whose nonzero irreducible blocks, under \emph{every} common
  integer determinant twist \(\det^{-z}\) (\(z\in\ZZ\)), simultaneously violate
  the out-of-slot length condition~\eqref{eq:lengthgate} below
  (\(\ell(\beta)+\ell(\delta)>N-n\)) and satisfy \(|\beta|+|\delta|>H_0\).
  Then \(\sup_{\CCc_{\mathrm{deep}}(H_0)} Q(M) = \sup_{\CCc_{\mathrm{all}}} Q(M)\).
\end{enumerate}
\end{theorem}

\begin{proof}
Consider the direct-sum symmetrization
\(\widetilde{M}(F)=\bigoplus_{\gamma\in\Gamma}M(\gamma\cdot F)\), with
\(\Gamma\) permuting summands. Because \(\gamma\cdot P_n=P_n\), we have
\(\rk_K\widetilde{M}(P_n)=|\Gamma|\,d(M)\). Since \(\mathrm{Ch}_1^0\) is
\(GL(V)\)-invariant and \(V^n\) is irreducible, the finite intersection of the
nonempty open sets
\(\U_\gamma=\{\mathbf{v}\in V^n:\rk M(\gamma(\prod_j v_j))=R(M)\}\) contains
a \(K\)-rational point, giving \(R(\widetilde{M})=|\Gamma|\,R(M)\) and
\(Q(\widetilde{M})=Q(M)\).

For an arbitrary \(M\in\CCc_{\mathrm{all}}\), introduce an \(N\times N\) matrix
\(g=(g_{ab})\) of independent indeterminates representing \(\End(V)\), and set
\(S_D:=K[g]_D\) (\(d_D:=\dim_K S_D=\binom{N^2+D-1}{D}\)). Define
\(\LL_D:S^n V\to\Hom_K(S_D\otimes E_1,\,S_{D+n}\otimes E_2)\) by
\begin{equation}\label{eq:amp}
  \LL_D(F)(f(g)\otimes u) := f(g)\cdot M(g\cdot F)(u),
\end{equation}
with trivial \(GL(V)\)-action on \(E_1,E_2\) and right-translation action
\((\rho_D(h)f)(g):=f(gh)\) on \(S_D\). Direct substitution in~\eqref{eq:amp}
verifies \(\LL_D\in\CCc_{\mathrm{poly}\text{-}GL}\). For any fixed
\(F\in S^n V\), set \(a(F):=\rk_{K(g)}M(g\cdot F)\). Choosing \(a(F)\) columns
of \(M(g\cdot F)\) linearly independent over \(K(g)\) yields an injection
\((S_D)^{a(F)}\hookrightarrow\im\LL_D(F)\) in the integral domain \(K[g]\), so
\(\rk_K\LL_D(F)\ge d_D\,a(F)\); conversely, projecting \(S_{D+n}\otimes E_2\)
onto \(a(F)\) pivot rows embeds \(\im\LL_D(F)\) into \((S_{D+n})^{a(F)}\),
giving \(\rk_K\LL_D(F)\le d_{D+n}\,a(F)\). Specializing \(g=I_N\) shows
\(a(P_n)\ge d(M)\), while vanishing of all \((R(M)+1)\times(R(M)+1)\) minors of
\(M(\prod_j u_j)\) on \(V^n\) gives \(a(F)\le R(M)\) for every
\(F\in\mathrm{Ch}_1^0(K)\). Hence
\[
  Q(\LL_D) \ge \frac{d_D}{d_{D+n}}\,Q(M)
  = \left(\prod_{i=1}^n\frac{D+i}{N^2+D+i-1}\right)Q(M)
  \xrightarrow{D\to\infty} Q(M)
\]
(the approximation loss vanishes as \(D\to\infty\), though individual
\(\LL_D\) need not attain \(Q(M)\) at finite \(D\)). Since
\(\CCc_{\mathrm{poly}\text{-}GL}\subseteq\CCc_H\subseteq\CCc_{\mathrm{all}}\)
for each \(H\) and
\(\CCc_{\mathrm{poly}\text{-}GL}\subseteq\CCc_{\mathrm{rat}\text{-}GL}\subseteq\CCc_{\mathrm{all}}\),
taking suprema proves~(1).

For~(2), on linear functions \(\ell_{ab}(g)=g_{ab}\) we have
\((\rho_1(h)\ell_{ab})(g)=\sum_c h_{cb}\ell_{ac}\), so
\(K[g]_1\cong V^{\oplus N}\) is covariant, and Cauchy's decomposition gives
\(S_D\cong\bigoplus_{\lambda\vdash D,\,\ell(\lambda)\le N}\mathbb{S}_\lambda(K^N)\otimes\mathbb{S}_\lambda(V)\),
with \(\lambda\)-isotypic dimension \((\dim\mathbb{S}_\lambda K^N)^2\). Set
\(L:=H_0+2n+2\), and prune the \emph{source} of \(\LL_D\) by retaining only
those source Schur components \(\lambda\) satisfying
\(\lambda_i-\lambda_{i+1}>L\) for all \(1\le i\le N-1\) (leaving the target
untouched). By Pieri's rule, every nonzero equivariant block from source type
\(\lambda\) to target type \(\mu\) satisfies
\(\lambda_i\le\mu_i\le\lambda_i+n\) for all \(i\). Under the rational
highest-weight convention of Subsection~\ref{subsec:young}, twisting source and
target by \(\det^{-z}\) assigns positive part \(\beta\) to indices with
\(\lambda_i>z\) and negative part \(-\delta\) to indices with \(\mu_i<z\).
Because the \(N\) intervals \([\lambda_i,\mu_i]\) have length at most \(n<L\)
and are pairwise disjoint, at most one interval contains \(z\); thus
\(\ell(\beta)+\ell(\delta)\ge N-1>N-n\) and
\(|\beta|+|\delta|\ge(\lambda_1-z)_++(z-\mu_N)_+\ge\lambda_1-\mu_N\ge(N-1)L-n>H_0\)
for every \(z\in\ZZ\). The number of deleted source partitions is at most
\((N-1)(L+1)(D+1)^{N-2}\), and Weyl's dimension formula bounds each
\(\dim\mathbb{S}_\lambda K^N\) by \((D+1)^{\binom{N}{2}}\), so the deleted
source subspace has dimension at most
\(e_D=(N-1)(L+1)(D+1)^{N^2-2}=O(D^{N^2-2})=o(d_D)\). Restricting the source can
only decrease single-product rank while dropping target rank by at most
\((\dim E_1)e_D\), yielding a quotient at least
\((d(M)d_D-(\dim E_1)e_D)/(R(M)d_{D+n})\to Q(M)\) as \(D\to\infty\).
\end{proof}

\subsection{Universal bandwidth barrier for free-endpoint flattenings}

Consider any linear operator \(M:S^n V\to\Hom_K(E_1,E_2)\) whose source and
target retain full free symmetric endpoints,
\begin{equation}\label{eq:bandmodel}
  E_1 = \bigoplus_{k=0}^n (S^k V)^*\otimes A_k,\qquad
  E_2 = \bigoplus_{l=0}^n S^l V\otimes B'_l,
\end{equation}
with arbitrary finite-dimensional auxiliary spaces \(A_k,B'_l\), specified on
pure \(n\)-th powers by homogeneous matrix polynomials
\(L_{lk}:V\to\Hom_K(A_k,B'_l)\) of degree \(n-k-l\):
\begin{equation}\label{eq:bandsymbol}
  M_{lk}(v^n)(\alpha\otimes u) := \langle\alpha,v^k\rangle\, v^l\otimes L_{lk}(v)(u),
  \qquad 0\le n-k-l\le a,
\end{equation}
with \(L_{lk}=0\) whenever \(n-k-l\notin[0,a]\). The integer
\(a\in\{0,\dots,n\}\) is the \emph{bandwidth} of \(M\): it counts the maximum
number of linear factors extracted from a product and fed into the coupling
symbol \(L_{lk}\), while the remaining \(k\) input factors and \(l\) output
factors remain in full free symmetric powers. Applying an exterior differential
\(d_p:S^s V\otimes\Lambda^{p-1}V\to S^{s-1}V\otimes\Lambda^p V\) (or its dual)
extracts one slot regardless of \(p\); thus couplings of one-sided exterior
differentials have bandwidth \(a\le 1\), and two-sided single-step exterior
couplings have bandwidth \(a\le 2\).

\begin{theorem}[Two-sided character-orthogonality bandwidth barrier]\label{thm:bandwidth}
Let \(n\ge 2\), \(0\le a\le n\), and let \(M:S^n V\to\Hom_K(E_1,E_2)\) be any
nonzero linear flattening of the form~\eqref{eq:bandmodel}--\eqref{eq:bandsymbol}
(not assumed equivariant under any group).
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The rank quotient of \(M\) satisfies
  \begin{equation}\label{eq:unaband}
    Q(M) \le U(n,a) := \max_{0\le k\le n-a}\sum_{i=k-1}^{k+a}\binom{n-1}{i}.
  \end{equation}
  In particular, for every bandwidth \(0\le a\le n-3\),
  \(U(n,a)\le 2^{n-1}-1\), so no free-endpoint flattening of bandwidth at most
  \(n-3\) can certify \(\chow_K(P_n)\ge 2^{n-1}\). When \(a=o(\sqrt{n})\),
  \(U(n,a)\le(a+2)\binom{n-1}{\lfloor(n-1)/2\rfloor}=o(2^{n-1})\); when
  \(a/\sqrt{n}\to c\in(0,\infty)\), \(U(n,a)/2^{n-1}\) converges to the
  Gaussian mass \(\frac{1}{\sqrt{2\pi}}\int_{-c}^c e^{-t^2/2}\,dt<1\).
  \item At \(n=11\) (\(G_{11}=1024\)), \(U(11,1)=672\), \(U(11,2)=792\), and
  \(U(11,3)=912\). For any single-window coupling with
  \(k=l=\lfloor n/2\rfloor-\lceil\sqrt{n}\rceil\) and \(a=n-2k\), one has
  \(k\ge 2\) and \(Q(M)\le 2^{n-1}-2\sum_{i=0}^{k-2}\binom{n-1}{i}\le 2^{n-1}-2\)
  for all \(n\ge 12\).
\end{enumerate}
\end{theorem}

\begin{proof}
Let \(\Sigma:=\{1\}\times\{\pm 1\}^{n-1}\) denote the \(2^{n-1}\) Glynn sign
vectors \(s=(s_0,s_1,\dots,s_{n-1})\), set \(\chi_s:=\prod_{i=1}^{n-1}s_i\),
\(z_j(s):=\sum_{i=0}^{n-1}s_i x_{ij}\), and \(X_s:=\prod_{j=0}^{n-1}z_j(s)\),
so \(G_n P_n=\sum_{s\in\Sigma}\chi_s X_s\). By boolean character orthogonality
on \(\{\pm 1\}^{n-1}\), \(\sum_{s\in\Sigma}\chi_s f(s)=0\) for every polynomial
\(f(s_1,\dots,s_{n-1})\) of total degree at most \(n-2\).

For an ordered independent frame \(\mathbf{w}=(w_0,\dots,w_{n-1})\in V^n\),
substituting \(v=\sum_{j=0}^{n-1}t_j w_j\) into~\eqref{eq:bandsymbol} and
extracting \([t_0\cdots t_{n-1}]/n!\) gives the polarized action (for
\(0\le n-k-l\le a\), and \(0\) otherwise)
\begin{equation}\label{eq:polarized}
  M_{lk}(w_0\cdots w_{n-1})(\alpha\otimes e_{k,u})
  = \sum_{\substack{|I|=k,\,|J|=l\\ I\cap J=\varnothing}}
  \frac{k!\,l!\,(n-k-l)!}{n!}\,\langle\alpha,w_I\rangle\,
  w_J\otimes\widetilde{L}_{lk}\big((w_j)_{j\notin I\cup J}\big)(e_{k,u}),
\end{equation}
where \(w_I=\prod_{j\in I}w_j\), \(\{e_{k,u}\}\) and \(\{f_{l,v}\}\) are bases
of \(A_k\) and \(B'_l\), and \(\widetilde{L}_{lk}\) is the symmetric
multilinearization of \(L_{lk}\). Because \(w_0,\dots,w_{n-1}\) are linearly
independent, \(\{w_I:|I|=k\}\) and \(\{w_J:|J|=l\}\) are linearly independent
for every \(k,l\), so \(\rk_K M(w_0\cdots w_{n-1})\) equals the rank of the
compressed matrix \(C(\mathbf{w})\) with rows \((l,J,v)\), columns
\((k,I,u)\), and entries
\[
  C_{(l,J,v),(k,I,u)}(\mathbf{w})
  := \begin{cases}
    \frac{k!\,l!\,(n-k-l)!}{n!}\,\widetilde{L}_{lk;vu}\big((w_j)_{j\notin I\cup J}\big),
      & I\cap J=\varnothing,\ 0\le n-k-l\le a, \\
    0, & \text{otherwise.}
  \end{cases}
\]
Fix row and column index sets \(\mathcal{R},\mathcal{C}\) of size \(R=R(M)\)
with \(\Delta(\mathbf{w}):=\det C_{\mathcal{R},\mathcal{C}}(\mathbf{w})\not\equiv 0\).

Because each \(z(s)=(z_0(s),\dots,z_{n-1}(s))\) is a linearly independent frame,
the finite intersection of nonempty Zariski open subsets
\(\{g\in GL(V):\rk M(g\cdot P_n)\ge d(M)\}\) and
\(\{g\in GL(V):\rk M(g\cdot X_s)=R\text{ and }\Delta(gz(s))\neq 0\}\)
(\(s\in\Sigma\)) contains a \(K\)-rational point \(g\in GL(V)(K)\). Replacing
\(z_j(s)\) by \(g\cdot z_j(s)\), set \(H_s:=M(g\cdot X_s)\),
\(F_s:=\im H_s\subseteq E_2\) (\(\dim F_s=R\)), and
\(F:=\bigoplus_{s\in\Sigma}F_s\) (\(\dim F=G_n R\)). Define \(J:E_1\to F\) by
\(Ja=(H_s a)_{s\in\Sigma}\) and \(D_{\mathrm{sum}}:F\to E_2\) by
\(D_{\mathrm{sum}}(y_s)_s=\sum_{s\in\Sigma}\chi_s y_s\), so
\(D_{\mathrm{sum}}\circ J=G_n M(g\cdot P_n)\). For any subspaces
\(Z\subseteq\ker D_{\mathrm{sum}}\subseteq F\) and
\(Z'\subseteq(\im J)^\perp\subseteq F^*\) satisfying \(Z'\perp Z\),
\(D_{\mathrm{sum}}|_{\im J}\) factors through \((Z')^\perp/Z\), giving
\begin{equation}\label{eq:doubleloss}
  d(M) \le \rk_K(D_{\mathrm{sum}}\circ J) \le \dim_K F - \dim_K Z - \dim_K Z'.
\end{equation}

At each \(s\in\Sigma\), choose dual functionals \(\alpha_{s,I}\in(S^k V)^*\)
and \(\beta_{s,J}\in(S^l V)^*\) satisfying
\(\langle\alpha_{s,I},z_{I'}(s)\rangle=\delta_{I,I'}\) and
\(\langle\beta_{s,J},z_{J'}(s)\rangle=\delta_{J,J'}\). Set
\(a_{sc}:=\alpha_{s,I_c}\otimes e_{k_c,u_c}\in E_1\) for
\(c=(k_c,I_c,u_c)\in\mathcal{C}\) and
\(b_{sr}:=\beta_{s,J_r}\otimes f_{l_r,v_r}^*\in E_2^*\) for
\(r=(l_r,J_r,v_r)\in\mathcal{R}\). Because the pairing matrix
\((\langle b_{sr},H_s a_{sc}\rangle)_{r,c}\) equals the invertible matrix
\(C_{\mathcal{R},\mathcal{C}}(z(s))\), the vectors
\(\{H_s a_{sc}:c\in\mathcal{C}\}\) form a basis of \(F_s\) and
\(\{b_{sr}|_{F_s}:r\in\mathcal{R}\}\) form a basis of \(F_s^*\). Evaluating
\(H_s a_{sc}\) at the same \(s\) replaces
\(\langle\alpha_{s,I_c},z_{I'}(s)\rangle\) by \(\delta_{I_c,I'}\), so by
\eqref{eq:polarized} every coordinate of \(H_s a_{sc}\) in \(E_2\) is a
polynomial in \(s\) of degree at most \(l+(n-k_c-l)=n-k_c\). Dually, for any
\(s\)-independent \(a\in E_1\), \(\langle b_{sr},H_s a\rangle\) is a polynomial
in \(s\) of degree at most \(n-l_r\).

Set \(K(t):=\sum_{0\le i\le t-2}B_i\). For each \(c\in\mathcal{C}\) and
\(T\subseteq\{1,\dots,n-1\}\) with \(|T|\le k_c-2\), putting
\(s_T:=\prod_{i\in T}s_i\) yields \(\deg_s(s_T H_s a_{sc})\le n-2\), so
\(\zeta_{c,T}:=(s_T H_s a_{sc})_{s\in\Sigma}\in\ker D_{\mathrm{sum}}\). For
each \(r\in\mathcal{R}\) and \(U\subseteq\{1,\dots,n-1\}\) with
\(|U|\le l_r-2\), \(\eta_{r,U}:=(\chi_s s_U b_{sr}|_{F_s})_{s\in\Sigma}\)
similarly annihilates \(\im J\). Pointwise basis independence and character
independence give \(\dim_K Z=\sum_{c\in\mathcal{C}}K(k_c)\) and
\(\dim_K Z'=\sum_{r\in\mathcal{R}}K(l_r)\) for
\(Z=\Span\{\zeta_{c,T}\}\) and \(Z'=\Span\{\eta_{r,U}\}\). Their pairing is
\[
  \langle\eta_{r,U},\zeta_{c,T}\rangle
  = \sum_{s\in\Sigma}\chi_s s_U s_T\,C_{r,c}(z(s)).
\]
Whenever \(k_c\ge 2\) and \(l_r\ge 2\), either \(C_{r,c}\equiv 0\) or
\(I_c\cap J_r=\varnothing\) with \(0\le n-k_c-l_r\le a\), in which case
\(\deg_s(s_U s_T C_{r,c})\le(l_r-2)+(k_c-2)+(n-k_c-l_r)=n-4\le n-2\) and the
signed character sum vanishes identically. Hence \(Z'\perp Z\).

Because \(\det C_{\mathcal{R},\mathcal{C}}(z(s))\neq 0\), there is a bijection
\(\pi:\mathcal{C}\to\mathcal{R}\) with \(C_{\pi(c),c}\not\equiv 0\), forcing
\(n-a\le k_c+l_{\pi(c)}\le n\). Pairing \(c\) with \(\pi(c)\) in
\eqref{eq:doubleloss} gives
\[
  d(M) \le \sum_{c\in\mathcal{C}}\big(G_n - K(k_c) - K(l_{\pi(c)})\big)
  = \sum_{c\in\mathcal{C}}\sum_{i=k_c-1}^{n-l_{\pi(c)}} B_i.
\]
Setting \(k'_c:=\min(k_c,n-a)\in[0,n-a]\) embeds \([k_c-1,n-l_{\pi(c)}]\) into
\([k'_c-1,k'_c+a]\), proving~\eqref{eq:unaband}. When \(a\le n-3\), the window
\([k-1,k+a]\) misses at least one endpoint \(B_0=1\) or \(B_{n-1}=1\), giving
\(U(n,a)\le 2^{n-1}-1\). The asymptotics follow from unimodality of \(B_i\) and
the central limit theorem for \(\mathrm{Bin}(n-1,1/2)\). For~(2), direct
evaluation of~\eqref{eq:unaband} gives \(U(11,1)=672\), \(U(11,2)=792\), and
\(U(11,3)=912\). For \(k(n)=\lfloor n/2\rfloor-\lceil\sqrt{n}\rceil\), direct
inspection verifies \(k(n)\ge 2\) for \(12\le n\le 25\), while for \(n\ge 26\)
we have \(\lfloor n/2\rfloor\ge(n-1)/2\) and
\(\lceil\sqrt{n}\rceil<\sqrt{n}+1\), so
\(k(n)>(n-3)/2-\sqrt{n}=(\sqrt{n}-1)^2/2-2>2\), proving~(2).
\end{proof}

\begin{remark}[Scope relative to unrestricted linear flattenings]
Theorem~\ref{thm:bandwidth} applies to all linear flattenings retaining full
free symmetric endpoints~\eqref{eq:bandmodel}--\eqref{eq:bandsymbol} with
bandwidth \(a\le n-3\) (and any alternating or symplectic coupling fitting
\eqref{eq:bandmodel}--\eqref{eq:bandsymbol} with \(a\le n-3\) is likewise
capped at \(U(n,a)\le 2^{n-1}-1\)). Unrestricted single-matrix flattenings
without bandwidth or diagram constraints remain open in general.
\end{remark}

\subsection{Shared-output Young flattenings under quadratic box budgets}\label{subsec:young}

Fix a common determinant twist on source and target, and label rational
irreducible \(GL(V)\)-modules \(E_{\eta,\theta}(V)\)
(\(\ell(\eta)+\ell(\theta)\le N\)) by highest weight
\((\eta_1,\dots,\eta_{\ell(\eta)},0,\dots,0,-\theta_{\ell(\theta)},\dots,-\theta_1)\).
Decompose the dualized source and the target as
\[
  E_1^* = \bigoplus_{\alpha,\beta} E_{\alpha,\beta}(V)\otimes U_{\alpha\beta},
  \qquad
  E_2 = \bigoplus_{\gamma,\delta} E_{\gamma,\delta}(V)\otimes Z_{\gamma\delta},
\]
so \(E_1=\bigoplus_{\alpha,\beta}E_{\beta,\alpha}(V)\otimes U_{\alpha\beta}^*\).
By Pieri's rule and Schur's lemma, a nonzero \(GL(V)\)-equivariant map from
\(E_{\beta,\alpha}(V)\) to \(E_{\gamma,\delta}(V)\) linear in \(S^n V\) exists
(uniquely up to scalar) if and only if
\begin{equation}\label{eq:pieri}
  \alpha/\delta\ \text{and}\ \gamma/\beta\ \text{are horizontal strips},\qquad
  k:=|\alpha|-|\delta|\ge 0,\quad l:=|\gamma|-|\beta|\ge 0,\quad k+l=n.
\end{equation}
Group active pairs \((\alpha,\gamma)\) by \(p=(k,\beta,\delta)\), and set
\(H_p:=E_{\beta,\delta}\), \(D_p(u):=\dim_K H_p(K^u)\), and
\(h_{\mathrm{box}}:=\max(|\beta|+|\delta|)\) over all nonzero blocks.

\begin{theorem}[Weyl dimension ceiling and exponential deficit under quadratic box budgets]\label{thm:young}
Let \(M\in\CCc_{\mathrm{rat}\text{-}GL}\) be a nonzero equivariant flattening
presented under a single common determinant twist.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Suppose every nonzero block satisfies the out-of-slot length gate
  \begin{equation}\label{eq:lengthgate}
    \ell(\beta) + \ell(\delta) \le M_0 := N - n.
  \end{equation}
  Then for each group \(p=(k,\beta,\delta)\) there is a compatibly normalized
  multiplicity matrix
  \(T_p\in(\bigoplus_\alpha U_{\alpha\beta})\otimes(\bigoplus_\gamma Z_{\gamma\delta})\)
  of rank \(s_p=\rk_K T_p\) such that
  \begin{equation}\label{eq:younggroup}
    \sum_p C_k D_p(M_0)s_p \le R(M),\qquad
    d(M) \le \sum_p C_k^2 D_p(N)s_p,\qquad
    Q(M) \le \max_{s_p>0} C_k\,\frac{D_p(N)}{D_p(M_0)}.
  \end{equation}
  Whenever \(h_{\mathrm{box}}\le M_0\) and \(h_{\mathrm{box}}<2t_0\) with
  \(t_0:=M_0+1-h_{\mathrm{box}}\),
  \begin{equation}\label{eq:weylratio}
    Q(M) \le \binom{n}{\lfloor n/2\rfloor}\,
    \frac{(1+n/t_0)^{h_{\mathrm{box}}}}{1 - h_{\mathrm{box}}^2/(4t_0^2)},
  \end{equation}
  so \(h_{\mathrm{box}}\le(\frac{1}{2}-\eps)n\log n\) implies
  \(Q(M)=o(2^{n-1})\).
  \item \emph{Quadratic box budget.} If \(n\ge 128\) and
  \(h_{\mathrm{box}}\le n^2/1024\) (which implies~\eqref{eq:lengthgate}), then
  \begin{equation}\label{eq:quadbox}
    Q(M) \le 2^{n-1} - 2^{n/10}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Split \(V=A_0\oplus W\), where \(A_0=\Span_K\{x_{0j}:0\le j<n\}\)
(\(\dim A_0=n\)) and \(W=\Span_K\{x_{ij}:1\le i<n,\,0\le j<n\}\)
(\(\dim W=M_0=N-n\)), and set \(X_0:=\prod_{j=0}^{n-1}x_{0j}\). Realize each
\(E_{\eta,\theta}(V)\) as the unique highest-weight Cartan component inside
\(\mathbb{S}_\eta V\otimes\mathbb{S}_\theta V^*\); weight vectors whose
positive and negative tensor factors have disjoint coordinate supports are
preserved without loss by the Cartan projection. Under~\eqref{eq:lengthgate},
restricting \(H_p(V)\) to \(GL(W)\) contains \(H_p(W)\) with multiplicity one,
on which \(GL(A_0)\) acts trivially because all \(|\beta|+|\delta|\) letters
lie in \(W\).

For a fixed group \(p=(k,\beta,\delta)\), define canonical \(GL(V)\)-equivariant
maps \(B_\alpha:S^k V\otimes H_p(V)^*\to E_{\alpha,\beta}(V)\) (via Pieri
projection \(S^k V\otimes\mathbb{S}_\delta V\to\mathbb{S}_\alpha V\) followed
by Cartan projection with \(\mathbb{S}_\beta V^*\)) and
\(B'_\gamma:S^l V\otimes H_p(V)\to E_{\gamma,\delta}(V)\). For every
\(k\)-subset \(I\subseteq\{0,\dots,n-1\}\) with \(x_{0I}=\prod_{j\in I}x_{0j}\),
evaluating \(B_\alpha(x_{0I},-)\) on a disjoint-support highest-weight vector
of \(H_p(W)^*\) is nonzero (otherwise base change and Zariski density would
kill the Pieri projection identically) and hence injective on the irreducible
\(GL(W)\)-module \(H_p(W)^*\); similarly \(B'_\gamma(x_{0,I^c},-)\) is
injective on \(H_p(W)\). Composing \((k,l)\)-polarization
\(S^n V\to S^k V\otimes S^l V\) with \(\mathrm{id}_{H_p(V)}\) and
\(B_\alpha\otimes B'_\gamma\) yields a compatibly normalized basis morphism
for each active pair \((\alpha,\gamma)\) in group \(p\), assembling the scalar
coefficients of \(M\) into a single multiplicity matrix \(T_p\) of rank
\(s_p\).

On \(P_n\) (or \(X_0\)), each group \(p\) factors after \((k,l)\)-polarization
through the forward catalytic image \(W_{n-k}(F)\otimes H_p(V)\otimes\im T_p\)
(equivalently, \(\mathrm{Cat}_{k,l}(F)\otimes\mathrm{id}_{H_p(V)}\otimes T_p\),
with \(W_{n-k}(F)\cong W_k(F)^*\)).
Since \(\rk\mathrm{Cat}_{k,l}(P_n)=C_k^2\) and \(\rk\mathrm{Cat}_{k,l}(X_0)=C_k\),
subadditivity across groups gives \(d(M)\le\sum_p C_k^2 D_p(N)s_p\) and
\(R(M)\le\sum_p C_k D_p(N)s_p\). For the lower bound on \(R(M)=\rk M(X_0)\),
restrict each source summand \(E_{\beta,\alpha}(V)\) in~\(E_1\) (with its own
fixed~\(\beta\)) to the direct sum of the unique symmetric copies
\((S^k A_0^*)_I\otimes H_p(W)\) (keeping all \(|\beta|\) positive boxes in
\(W\) and placing the \(k=|\alpha|-|\delta|\) negative boxes of the horizontal
strip \(\alpha/\delta\) in \(A_0^*\) with \(T_{A_0}\)-weight \(-e_I\)), and
project each target summand \(E_{\gamma,\delta}(V)\) in~\(E_2\) (with its own
fixed~\(\delta\)) onto the direct sum of the unique symmetric copies
\((S^l A_0)_{I^c}\otimes H_p(W)\) (keeping all \(|\delta|\) negative boxes in
\(W^*\) and placing the \(l=|\gamma|-|\beta|\) positive boxes of the horizontal
strip \(\gamma/\beta\) in \(A_0\) with \(T_{A_0}\)-weight \(e_{I^c}\)).
Because \(X_0\) is \(GL(W)\)-invariant of \(T_{A_0}\)-weight
\(e_{[n]}=(1,\dots,1)\) and the irreducible \(GL(W)\)-modules
\(H_p(W)=E_{\beta,\delta}(W)\) are pairwise non-isomorphic under
\(\ell(\beta)+\ell(\delta)\le M_0=\dim W\), Schur's lemma forces any nonzero
compressed matrix element from block \((p_1,I_1)\) to block \((p_2,I_2)\) to
satisfy \((\beta_1,\delta_1)=(\beta_2,\delta_2)\), while \(T_{A_0}\)-weight
conservation \(-e_{I_1}+e_{[n]}=e_{I_2^c}\) forces \(I_1=I_2\) and
\(k_1=|I_1|=k_2\); moreover, a group-\(p'\) morphism only connects source
label~\(\beta'\) to target label~\(\delta'\) with \(k'=|\alpha|-|\delta'|\),
locking \(p'=p_1=p_2\). Hence no cross-group leakage occurs and the compressed
operator is strictly block-diagonal across all \((p,I)\). Within each
\((p,I)\) block, selecting \(s_p\) linearly independent multiplicity directions
across \(\alpha\) gives exact block rank \(s_p D_p(M_0)\),
proving~\eqref{eq:younggroup}.

To prove~\eqref{eq:weylratio}, factor Weyl's dimension formula for
\(E_{\beta,\delta}(K^u)\) into \(\dim\mathbb{S}_\beta K^u\cdot\dim\mathbb{S}_\delta K^u\)
times the mixed cross-factor
\begin{equation}\label{eq:weylmixed}
  \frac{D_p(u)}{\dim\mathbb{S}_\beta K^u\,\dim\mathbb{S}_\delta K^u}
  = \prod_{i,j}\left(1 - \frac{\beta_i\delta_j}{(u+1-i-j+\beta_i)(u+1-i-j+\delta_j)}\right).
\end{equation}
Increasing \(u\) from \(M_0\) to \(N=M_0+n\) multiplies each box content factor
in \(\mathbb{S}_\beta\) and \(\mathbb{S}_\delta\) by at most \(1+n/t_0\),
while the cross-factor is at most \(1\) at \(u=N\) and at least
\(1-|\beta||\delta|/t_0^2\ge 1-h_{\mathrm{box}}^2/(4t_0^2)\) at \(u=M_0\),
giving~\eqref{eq:weylratio}.

Now assume \(n\ge 128\) and \(h_{\mathrm{box}}\le n^2/1024\), and set
\(t:=\lfloor n/6\rfloor\ge 21\) and \(L_0:=\sum_p C_k D_p(M_0)s_p\). Replacing
\(M\) by its transpose \(M^*\) if needed (swapping \(k\) with \(l=n-k\)), we
may assume groups with \(k\ge m_+:=\lceil n/2\rceil\) contribute at least
\(L_0/2\). In~\eqref{eq:weylmixed} we have
\(v_0:=M_0+1-h_{\mathrm{box}}>0.99n^2\), so the mixed factor lies in
\([1/2,1]\) and
\(D_p(N)/D_p(M_0)\le 2(1+n/v_0)^{h_{\mathrm{box}}}\le 2^{1+n/512}=:F_*\),
whence \(R(M)\le F_* L_0\).

Next (passing to an embedding of the finitely generated coefficient subfield into \(\CC\), which preserves all ranks), embed any \(\mathbb{S}_\lambda\CC^u\) (\(d_0=|\lambda|\le h_{\mathrm{box}}\),
\(u\in\{M_0,N\}\)) isometrically into \((\CC^u)^{\otimes d_0}\). For any fixed
\(t\)-subset of tensor slots, tracing out the remaining \(d_0-t\) slots of the
normalized projector of \(\mathbb{S}_\lambda\CC^u\) produces a
\(U(u)\)-commuting positive operator on \((\CC^u)^{\otimes t}\) of trace \(1\).
By Schur--Weyl duality, projecting those \(t\) retained slots onto a fixed
\(\le n\)-dimensional coordinate subspace \(E\subseteq\CC^u\) leaves trace at
most \(\max_{\nu\vdash t}(\dim\mathbb{S}_\nu\CC^n/\dim\mathbb{S}_\nu\CC^u)\le((n+t)/(u-t))^t\).
Summing over all \(\binom{d_0}{t}\) choices of \(t\) slots bounds the dimension
fraction of weight vectors having at least \(t\) letters in \(E\) by
\[
  \binom{d_0}{t}\left(\frac{n+t}{u-t}\right)^t
  \le \left(\frac{3h_{\mathrm{box}}}{t}\cdot\frac{6}{5n}\right)^t
  \le \left(\frac{18\cdot 7}{5120}\right)^t < 40^{-t}.
\]

Consider the row-shear subgroup \(g_y\in GL(V)\) (\(y\in K^{n-1}\)) fixing
\(W\) pointwise and sending \(x_{0j}\mapsto x_{0j}+\sum_{i=1}^{n-1}y_i x_{ij}\),
so \(g_s X_0=X_s\) at each Glynn sign \(s=(1,s_1,\dots,s_{n-1})\in\Sigma\),
while the contragredient action fixes \(A_0^*\) and sends
\(x_{ij}^*\mapsto x_{ij}^*-y_i x_{0j}^*\) on \(W^*\). For each group
\(p=(k,\beta,\delta)\) with \(k\ge m_+\) and each \(k\)-subset
\(I\subseteq\{0,\dots,n-1\}\), choose \(s_p\) linearly independent multiplicity
directions across \(\alpha\) (dual to a row basis of \(T_p\)) and lift
\(s_p\) copies of \(H_p(W)\) into \(E_1\) via the canonical Pieri inclusion
\((S^k A_0^*)_I\otimes H_p(W)\hookrightarrow\mathbb{S}_\beta W\otimes\mathbb{S}_\alpha(A_0^*\oplus W^*)\to E_{\beta,\alpha}(V)\)
(which places the \(k\) fixed letters \(\{x_{0j}^*:j\in I\}\) in \(\alpha/\delta\)
and all \(|\beta|+|\delta|\) remaining letters in \(W\) and \(W^*\), preserving
disjoint supports under the Cartan projection). Denote this
\(s_p D_p(M_0)\)-dimensional source copy by \(V_{p,I}\); distinct pairs
\((p,I)\) occupy distinct \((GL(W)\times T_{A_0})\)-isotypic blocks and map
injectively into distinct blocks of \(E_2\) under \(M(X_0)\), so
\(\bigoplus_{k\ge m_+}\bigoplus_{|I|=k} V_{p,I}\) has dimension at least
\(L_0/2\) and \(M(X_0)\) is injective on it. Inside each copy of
\(H_p(W)\subseteq\mathbb{S}_\beta W\otimes(W^*)^{\otimes |\delta|}\), impose
the kernel condition that for every \(t\)-subset of the \(|\delta|\) negative
tensor slots of \(\mathbb{S}_\delta W^*\) and every \(y\in K^{n-1}\),
substituting \(x_{ij}^*\mapsto y_i x_{0j}^*\) into those \(t\) slots vanishes.
For each fixed \(y\neq 0\), acting on the negative Schur factor
\(\mathbb{S}_\delta W^*\), this combined map over all \(\binom{|\delta|}{t}\)
slot choices has rank at most \(40^{-t}\dim\mathbb{S}_\delta W^*\) (multiplying
by \(\dim\mathbb{S}_\beta W\) when viewed on
\(\mathbb{S}_\beta W\otimes\mathbb{S}_\delta W^*\)); since it is homogeneous of degree
\(t\) in \(y\in K^{n-1}\), its image across all \(y\) is spanned by at most
\(\binom{n+t-2}{t}\le 24^t\) specializations. Accounting for the mixed factor
\(\ge 1/2\), imposing this kernel condition across all \((p,I)\) with
\(k\ge m_+\) deletes a fraction at most \(2(24/40)^t\le 2(3/5)^{21}<1/4\),
leaving a subspace \(U\subseteq E_1\) of dimension
\(\dim_K U\ge\frac{3}{8}L_0\) on which \(M(X_0)\) is injective.

Pass further to the subspace \(U_0\subseteq U\) annihilated at \(X_0\) by all
short-cut groups \(p'=(k',\beta',\delta')\) with \(k'<b_0:=m_+-t\). On any
input \(a\in V_{p,I}\) of \(T_{A_0}\)-weight \(-e_I\) (\(k=|I|\ge m_+\)),
dual-Pieri contraction with \(X_0\in S^n A_0\) contracts only the \(k\) fixed
\(A_0^*\) letters of \(a\) (pairing \(A_0\) against \(W^*\) yields zero), so
any block with \(k'>k\) vanishes identically while any block with \(k'\le k\)
leaves \(k-k'\) fixed \(A_0^*\) letters in \(\mathbb{S}_{\delta'}V^*\); when
\(k'<b_0\) this forces \(k-k'\ge t\) letters of \(A_0^*\) in
\(\mathbb{S}_{\delta'}V^*\), so all short-cut groups combined have rank at
\(X_0\) at most
\(2\cdot 40^{-t}\sum_{k'<b_0}C_{k'}D_{p'}(N)s_{p'}\le 2\cdot 40^{-t}F_* L_0<L_0/8\),
giving \(\dim_K U_0\ge L_0/4\ge R(M)/(4F_*)\). By groupwise
\(GL(V)\)-equivariance, short-cut groups vanish on \((g_y X_0,g_y a)\) for all
\(a\in U_0\) and all \(y\). For every surviving group \(p'\) with
\(b_0\le k'\le k\), equivariance writes
\(M_{p'}(g_y X_0)(g_y a)=g_y\big(M_{p'}(X_0)(a)\big)\). In \(M_{p'}(X_0)(a)\),
the contraction with \(X_0\) consumes \(k'\) of the \(k\) fixed \(A_0^*\)
letters and leaves \(n-k'\) letters of \(A_0\) in \(S^{n-k'}A_0\), \(k-k'\)
leftover fixed \(A_0^*\) letters (fixed by \(g_y\)), all \(|\beta|\) positive
letters in \(W\) (fixed by \(g_y\)), and the \(W^*\) slots of
\(\mathbb{S}_{\delta'}V^*\) obtained linearly by slot permutation and Young
projection from the \(|\delta|\) untouched \(W^*\) slots of \(a\); because
substituting \(x_{ij}^*\mapsto -y_i x_{0j}^*\) into every \(t\)-subset of
those \(W^*\) slots annihilates \(a\), applying \(g_y\) to the \(W^*\) slots
of \(\mathbb{S}_{\delta'}V^*\) has degree at most \(t-1\) in \(y\). Combined
with the \(n-k'\) factors in \(S^{n-k'}A_0\), the polynomial map
\(y\mapsto M(g_y X_0)(g_y a)\) has degree at most
\(n-k'+t-1\le n-b_0+t-1\) for every \(a\in U_0\). Multiplying
\((M(X_s)g_s a)_{s\in\Sigma}\) by all boolean characters \(s_T\) with
\(|T|\le b_0-t-1=\lceil n/2\rceil-2t-1\ge t-1\) inside \(\ker D_{\mathrm{sum}}\)
in~\eqref{eq:doubleloss} gives
\[
  G_n R(M) - d(M) \ge K(b_0-t+1)\dim_K U_0
  \ge 2^{t-1}\cdot\frac{R(M)}{4F_*}
  = 2^{t-4-n/512} R(M).
\]
For \(n\ge 128\), \(t-4-n/512-n/10\ge\frac{497}{7680}n-\frac{29}{6}\ge 3.45>0\),
proving~\eqref{eq:quadbox}.
\end{proof}

\section{All-Parent Gradient Polynomial Certificates}\label{sec:gradient}

\subsection{The all-parent \texorpdfstring{\(D_1\)}{D1}-gradient model and cubic faithfulness}

Suppose we abandon linear flattenings and seek a polynomial Nullstellensatz or
Ideal Proof System~\cite{GrochowPitassi} refutation certifying that \(P_n\) is
not a sum of \(m\) ordinary products. Write a candidate \(m\)-term sum as
\(f_i=\prod_{a=0}^{n-1}L_{ia}\) (\(1\le i\le m\)) with
\(L_{ia}=\sum_{g\in[n]^2}\ell_{ia,g}x_g\) and parameter vector
\(\ell=(\ell_{ia,g})\in\AAf_K^{m n^3}\). Record each summand by its full
first-order gradient \(p_i:=\nabla f_i=(\partial_g f_i)_{g\in[n]^2}\in(S^{n-1}V)^{n^2}\).
By Euler's identity \(\sum_g x_g\partial_g F=nF\),
\(\nabla:S^n V\xrightarrow{\sim} W_{\mathrm{grad}}:=\nabla(S^n V)\) is a
linear isomorphism; put \(p:=\nabla P_n\in W_{\mathrm{grad}}\) and
\(R(p_1,\dots,p_m):=\sum_{i=1}^m p_i - p\in W_{\mathrm{grad}}\).

If denominators were allowed on the open locus \(\{\langle\ell_0,R\rangle\neq 0\}\),
the rational expression \(Q=\ell_0/\langle\ell_0,R\rangle\) would satisfy
\(\langle Q,R\rangle=1\) trivially. When \(Q:(W_{\mathrm{grad}})^m\to W_{\mathrm{grad}}^*\)
is required to be a \emph{polynomial} mapping without denominators, any
identity valid on a nonempty Zariski open subset \(\U\subseteq\AAf_K^{m n^3}\)
extends to all of \(\AAf_K^{m n^3}\), where its degree and multi-parent block
count are governed by the lowest degree in which the single-product cone
\(\mathrm{Ch}_1^0\subseteq S^n V\) satisfies a nonzero polynomial equation.
(This lower-bounds the total degree linearly in \(m\) and the expanded
multi-parent block support exponentially in \(m\); it does not by itself imply
exponential algebraic circuit size lower bounds for \(Q\).)

\begin{lemma}[Cubic faithfulness of the split-form cone]\label{lem:cubic}
Let \(K\) be a field of characteristic zero and \(n\ge 3\). If a homogeneous
polynomial \(\Psi\in K[S^n V]_d\) of degree \(d\in\{1,2,3\}\) vanishes on
every ordinary product \(\prod_{a=0}^{n-1}L_a\) (\(L_a\in V\)), then
\(\Psi=0\). (For \(n=2\), the same holds for \(d\in\{1,2\}\), while \(3\times 3\)
Hessian minors give nonzero cubics vanishing on \(\mathrm{Ch}_1^0\).)
\end{lemma}

\begin{proof}
Multiplying by a nonzero linear coordinate reduces \(d<3\) to \(d=3\). Polarize
\(\Psi\in K[S^n V]_3\) to a symmetric trilinear form
\(T:S^n V\times S^n V\times S^n V\to K\). Because pure \(n\)-th powers
\(\{v^n:v\in V\}\) span \(S^n V\) in characteristic zero and any three vectors
\(v_1,v_2,v_3\in V\) span a subspace \(E\subseteq V\) of dimension at most
\(3\), proving \(\Psi|_{S^n E}=0\) on \(E=K^3=\Span_K\{y_0,y_1,y_2\}\) forces
\(T(v_1^n,v_2^n,v_3^n)=0\) for all \(v_1,v_2,v_3\in V\), hence \(T=0\).

Let \(B_3\) be the \(10\)-element monomial basis of \(S^3 E\), so
\(\dim_K S^3((S^3 E)^*)=\binom{12}{3}=220\) and
\(\dim_K((S^3 E)^{\otimes 3})=10^3=1000\). Two finite integer-matrix full-rank
computations (which block-diagonalize over \(\ZZ\) into \(55\) small
multidegree blocks of degree \(9\) in \((y_0,y_1,y_2)\)) complete the proof:
\begin{itemize}
  \item \emph{Base case \(n=3\).} Expanding each of the \(220\) degree-\(3\)
  monomials in the \(10\) coefficients of a generic ternary split cubic
  \((\sum_{r=0}^2 a_r y_r)(\sum_{r=0}^2 b_r y_r)(\sum_{r=0}^2 c_r y_r)\) into
  the \(1000\) ordered triples of sorted degree-\(3\) words in \(a,b,c\) gives
  a \(220\times 1000\) integer matrix. Exact rational elimination over
  \(\QQ\) (reproduced by the companion exact-arithmetic script
  \texttt{verify\_paper4\_matrices.py}) confirms full row rank \(220\)
  (nonzero integer \(220\times 220\) minor across the blocks), so no nonzero
  cubic vanishes on \(\mathrm{Ch}_1^0(E)\) at \(n=3\).
  \item \emph{Degree-raising step \(n-1\to n\) (\(n\ge 4\)).} Expanding
  shared-factor triples \((Lg_1)\otimes(Lg_2)\otimes(Lg_3)\in(S^3 E)^{\otimes 3}\)
  (\(L\in E\), \(g_i\in S^2 E\)) into the \(1000\) basis triples of \(B_3^3\)
  across the \(\binom{5}{3}\cdot 6^3=2160\) coefficient
  monomials gives a \(1000\times 2160\) integer incidence matrix of full row
  rank \(1000\) over \(\ZZ\) (likewise confirmed by
  \texttt{verify\_paper4\_matrices.py}), proving
  \(\Span_K\{(Lg_1)\otimes(Lg_2)\otimes(Lg_3)\}=(S^3 E)^{\otimes 3}\).
  Multiplying \(g_1,g_2,g_3\) separately by arbitrary degree-\((n-3)\)
  monomials shows \(\{(Lh_1)\otimes(Lh_2)\otimes(Lh_3):L\in E,\,h_i\in S^{n-1}E\}\)
  spans \((S^n E)^{\otimes 3}\). By induction, for every fixed \(L\in E\) the
  cubic \(h\mapsto\Psi(Lh)\) vanishes on \(\mathrm{Ch}_1^0(E)\) in degree
  \(n-1\), hence vanishes identically on \(S^{n-1}E\); polarizing yields
  \(T(Lh_1,Lh_2,Lh_3)=0\) for all \(h_i\in S^{n-1}E\), so \(T=0\).
\end{itemize}
For \(n=2\), the same polarization reduction on \(E=K^2\) is immediate: every
binary quadratic splits over \(\KK\), so no nonzero polynomial vanishes on
\(\mathrm{Ch}_1^0(K^2)\).
\end{proof}

\subsection{Truncated inverse system, \texorpdfstring{\((b+1)^m\)}{(b+1)\textasciicircum m} support, and sharpness}

Decompose any polynomial map \(Q:(W_{\mathrm{grad}})^m\to W_{\mathrm{grad}}^*\)
into multi-parent homogeneous components \(Q=\sum_{a\in\ZZ_{\ge 0}^m}Q_a\),
where \(Q_a(\lambda_1 p_1,\dots,\lambda_m p_m)=\lambda_1^{a_1}\cdots\lambda_m^{a_m}Q_a(p_1,\dots,p_m)\).

\begin{theorem}[All-parent \(D_1\)-gradient support and degree barrier]\label{thm:gradient}
Let \(K\) be a field of characteristic zero, \(n\ge 2\), and \(m\ge 1\). Let
\(b\ge 1\) be any integer such that no nonzero homogeneous polynomial of degree
\(\le b\) vanishes on \(\mathrm{Ch}_1^0\subseteq S^n V\) (in particular,
\(b=3\) for all \(n\ge 3\) and \(b=2\) for \(n=2\) by Lemma~\ref{lem:cubic}).
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Suppose a polynomial map \(Q:(W_{\mathrm{grad}})^m\to W_{\mathrm{grad}}^*\)
  satisfies
  \begin{equation}\label{eq:gradref}
    1 = \Big\langle Q(p_1,\dots,p_m),\ \sum_{i=1}^m p_i - p\Big\rangle
  \end{equation}
  on a nonempty Zariski open subset \(\U\subseteq\AAf_K^{m n^3}\). Then for
  \emph{every} tuple \(a=(a_1,\dots,a_m)\in\{0,1,\dots,b\}^m\),
  \begin{equation}\label{eq:blockvalue}
    \langle Q_a(p,\dots,p),\,p\rangle
    = -\frac{(a_1+\cdots+a_m)!}{a_1!\cdots a_m!} \neq 0.
  \end{equation}
  In particular, \(Q\) has at least \((b+1)^m\) distinct nonzero multi-parent
  homogeneous blocks (at least \(4^m\) for \(n\ge 3\)), contains the top block
  \(a=(b,\dots,b)\), and satisfies \(\deg Q\ge bm\) (so \(\deg Q\ge 3m\) for
  \(n\ge 3\)).
  \item \emph{Nonlinear residual exclusion.} No finite sum of products
  \(H_\nu(p_1,\dots,p_m)\prod_{j=1}^{d_\nu}\ell_{\nu,j}(R)\) with
  \(d_\nu\ge 1\), \(\ell_{\nu,j}\in W_{\mathrm{grad}}^*\), and multidegree
  \(a^{(\nu)}\in\ZZ_{\ge 0}^m\) satisfying
  \begin{equation}\label{eq:nonlinzone}
    d_\nu + \sum_{i=1}^m \min\!\big(a_i^{(\nu)},b\big) \le bm
  \end{equation}
  can equal \(1\) on any nonempty Zariski open subset \(\U\subseteq\AAf_K^{m n^3}\).
  In particular, no pure residual polynomial in \(R\) with zero constant term
  and degree at most \(bm\) can equal \(1\) on \(\U\), and no homogeneous
  equation of degree \(d\le bm\) vanishes on the \(m\)-th secant cone
  \(\mathrm{Ch}_m\) (so no degree-\(d\) secant equation, existence obstruction,
  or multiplicity obstruction exists in degrees \(d\le bm\); higher degrees
  \(d\ge bm+1\) remain unrestricted by this theorem).
\end{enumerate}
\end{theorem}

\begin{proof}
Because \(\AAf_K^{m n^3}\) is irreducible and \(K\) is infinite,
\eqref{eq:gradref} holds identically in \(K[\{\ell_{ia,g}\}]\). Let
\(A_{\mathrm{cone}}:=K[\mathrm{Ch}_1^0]=\bigoplus_{d\ge 0}A_{\mathrm{cone},d}\)
be the graded coordinate ring of \(\nabla(\mathrm{Ch}_1^0)\subseteq W_{\mathrm{grad}}\);
by assumption, \(A_{\mathrm{cone},d}=\Sym^d(W_{\mathrm{grad}}^*)\) for all
\(0\le d\le b\). Form the truncated Artinian algebra
\(B:=K[z_1,\dots,z_m]/(z_1^{b+1},\dots,z_m^{b+1})\) and set
\(S:=\sum_{i=1}^m z_i\in B\). Since every relation in the defining ideal of
\(A_{\mathrm{cone}}^{\otimes m}\) has degree at least \(b+1\) in at least one
factor \(i\) and \(z_i^{b+1}=0\) in \(B\), evaluation at \(z_i p\) descends to
a \(K\)-algebra homomorphism \(\Phi:A_{\mathrm{cone}}^{\otimes m}\to B\)
characterized on linear coordinates by \(\Phi(\ell(p_i))=z_i\ell(p)\).

Applying \(\Phi\) to~\eqref{eq:gradref} sends \(\ell(R)\) to \((S-1)\ell(p)\),
giving in \(B\):
\[
  1 = (S-1)\sum_{a\in\{0,\dots,b\}^m} z_1^{a_1}\cdots z_m^{a_m}\,
  \langle Q_a(p,\dots,p),\,p\rangle.
\]
Since \(S^{bm+1}=0\) in \(B\), \((1-S)^{-1}=\sum_{k=0}^{bm}S^k\) in \(B\).
Multiplying by \(-(1-S)^{-1}\) and equating coefficients of
\(z_1^{a_1}\cdots z_m^{a_m}\) (\(0\le a_i\le b\)) proves~\eqref{eq:blockvalue},
forcing \(Q_a\neq 0\) for all \((b+1)^m\) tuples \(a\) and \(\deg Q\ge bm\).

For~(2), define \(\LL:A_{\mathrm{cone}}^{\otimes m}\to K\) by
\[
  \LL(F) := \frac{[z_1^b\cdots z_m^b]\big(\Phi(F)\cdot(1-S)^{-1}\big)}{(bm)!/(b!)^m},
\]
so \(\LL(1)=1\). For any summand \(F_\nu\) satisfying~\eqref{eq:nonlinzone},
\(\Phi(F_\nu)=c_\nu z_1^{a_1^{(\nu)}}\cdots z_m^{a_m^{(\nu)}}(S-1)^{d_\nu}\)
for some \(c_\nu\in K\). If \(a_i^{(\nu)}\ge b+1\) for some \(i\), then
\(\Phi(F_\nu)=0\) and \(\LL(F_\nu)=0\). Otherwise \(a_i^{(\nu)}\le b\) for all
\(i\), so \(\sum_i a_i^{(\nu)}+d_\nu\le bm\); canceling one factor of \(1-S\)
gives \(\Phi(F_\nu)(1-S)^{-1}=-c_\nu z_1^{a_1^{(\nu)}}\cdots z_m^{a_m^{(\nu)}}(S-1)^{d_\nu-1}\),
of total degree at most \(bm-1\), so its \([z_1^b\cdots z_m^b]\) coefficient
vanishes. Thus \(\LL\) kills every sum of such terms and the sum cannot equal
\(1\). Finally, if a homogeneous polynomial \(H\) on \(W_{\mathrm{grad}}\) of
degree \(d\le bm\) vanishes on the \(m\)-th secant cone \(\mathrm{Ch}_m\), then
for every arbitrary \(q\in W_{\mathrm{grad}}\) the evaluation homomorphism
\(\Phi_q:A_{\mathrm{cone}}^{\otimes m}\to B\) sending
\(\ell(p_i)\mapsto z_i\ell(q)\) (well-defined because
\(I_{\le b}(\mathrm{Ch}_1^0)=0\) and \(z_i^{b+1}=0\)) yields
\(0=\Phi_q(H(p_1+\cdots+p_m))=H(Sq)=H(q)S^d\) in \(B\). Since \(d\le bm\),
choosing any \(0\le a_i\le b\) with \(\sum_{i=1}^m a_i=d\) gives coefficient
\([z_1^{a_1}\cdots z_m^{a_m}]S^d=d!/(a_1!\cdots a_m!)\neq 0\) in characteristic
zero, so \(S^d\neq 0\) in \(B\) and therefore \(H(q)=0\) for all
\(q\in W_{\mathrm{grad}}\), i.e., \(H\equiv 0\).
\end{proof}

\begin{remark}[Named slot coordinates]\label{rem:named-slot}
If \(Q\) depends directly on the named linear-factor coefficients
\(\ell_{ia,g}\) rather than only on \(p_i\), averaging over the
product-preserving slot torus \((K^\times)^{m(n-1)}\) and slot permutations
\(S_n^m\) reduces the identity to the tensor product
\(\bigotimes_{i=1}^m R_{\mathrm{bal},i}\) of slot-balanced graded subalgebras
\(R_{\mathrm{bal},i}=\bigoplus_{j\ge 0}S^n(S^j V^*)\). Here
\(R_{\mathrm{bal},i,0}=K\), and in degree~\(1\) the balanced block
\(R_{\mathrm{bal},i,1}=S^n(V^*)\cong W_{\mathrm{grad}}^*\) coincides with the
degree-\(1\) product coordinates, while \(I_2(\mathrm{Ch}_1^0)=0\)
(Lemma~\ref{lem:cubic}) ensures only an \emph{injection}
\[
  A_{\mathrm{cone},i,2} \cong S^2(W_{\mathrm{grad}}^*)
  \hookrightarrow R_{\mathrm{bal},i,2}
\]
(strict for \(n\ge 3\); at \(n=3\), \(\dim S^3(S^2 V^*)=16{,}215\) exceeds
\(\dim S^2(S^3 V^*)=13{,}695\)). Defining a map
\(\phi_i:R_{\mathrm{bal},i}\to K[z_i]/(z_i^3)\) by setting \(\phi_i(1)=1\),
\(\phi_i(\ell)=z_i\ell(p)\) on \(R_{\mathrm{bal},i,1}\), \(\phi_i(h)=z_i^2 h(p)\)
on \(A_{\mathrm{cone},i,2}\), \(\phi_i(c)=z_i^2\lambda_i(c)\) on a linear
complement \(C_i\) of \(A_{\mathrm{cone},i,2}\) in \(R_{\mathrm{bal},i,2}\)
for any chosen \(K\)-linear functional \(\lambda_i:C_i\to K\) (for instance
\(\lambda_i=0\)), and \(\phi_i=0\) on \(R_{\mathrm{bal},i,\ge 3}\) yields a
well-defined \(K\)-algebra homomorphism,
because every product of two degree-\(1\) elements lands in
\(A_{\mathrm{cone},i,2}\) and every product of total degree \(\ge 3\) vanishes
in \(K[z_i]/(z_i^3)\). Tensoring over \(i=1,\dots,m\) maps
\(\ell(p_i)\mapsto z_i\ell(p)\) into the truncated algebra
\(K[z_1,\dots,z_m]/(z_1^3,\dots,z_m^3)\) and forces a nonzero slot-balanced
block of \(Q\) of degree \(2\) in every slot of every parent (total slot degree
\(\ge 2nm\)).
\end{remark}

\begin{example}[Sharpness at \(n=3,m=1\)]\label{ex:sharp-n3m1}
Restrict \(X\) at \(n=3\) to the \(3\)-variable slice setting the diagonal to
\((x,x,y)\), the directed \(3\)-cycle \((0,1),(1,2),(2,0)\) to \((z,z,z)\), and
the remaining three entries to \(0\). Then \(P_3\) becomes \(x^2 y+z^3\), whose
\(3\times 3\) Hessian determinant is \(-24 x^2 z\). By linear change of
variables from \(y_0 y_1 y_2\), the Hessian determinant of any split ternary
cubic is a scalar multiple of the cubic itself (zero if its factors are
dependent). Taking the \(2\times 2\) minor comparing the coefficients of
\(x^2 y\) and \(x^2 z\) between a form and its Hessian determinant defines a
homogeneous quartic \(H\) on \(W_{\mathrm{grad}}\) vanishing on
\(\nabla(\mathrm{Ch}_1^0)\) with \(H(p)=-24\neq 0\). For \(m=1\),
\[
  1 = \frac{H(p_1)-H(p)}{-H(p)} = \langle Q(p_1),\,p_1-p\rangle
\]
yields a polynomial multiplier \(Q(p_1)\) of exact degree \(3=3m\) whose four
blocks pair with \(p\) to \((-1,-1,-1,-1)\), matching~\eqref{eq:blockvalue}.
(At \(n=3\) the degree-\(4\) Brill ideal on \(K^3\) has dimension \(35\); note,
however, that this ternary-cubic quartic does not automatically produce a
degree-\(4\) equation on \(\mathrm{Ch}_1^0(K^4)\) for \(n\ge 4\).)
\end{example}

\section{Flat-Limit Transfer Failure}\label{sec:flat}

\subsection{True-quotient ideal increments and the Smith-factor jump formula}

Let \(P_n=\sum_{i=1}^m\lambda_i F_i\) be an exact decomposition over \(K\) with
\(\lambda_i\in K^\times\) and nonzero products
\(F_i=\prod_{u=0}^{n-1}L_{iu}\in S^n V\) (having discarded any zero-weight term
or term containing a zero factor \(L_{iu}=0\)). For each summand \(i\), its
\emph{true differential quotient algebra} is the graded Gorenstein algebra
\(A_i:=D/\Ann(F_i)=\bigoplus_{j=0}^n A_{ij}\), with canonical projection
\(\pi_i:D\to A_i\) and \(H_{ij}:=\dim_K A_{ij}=\dim_K W_j(F_i)=H_{i,n-j}\le C_j\)
by the nondegenerate pairing \(([f],[g])\mapsto(fg)(F_i)\).

Write \(\PPc_j:=W_j(P_n)=D_{n-j}(P_n)\) (\(\dim_K\PPc_j=C_j^2\)) and
\(\JJ:=\Ann(P_n)_2\subseteq D_2\). For any batch \(S\subseteq\{1,\dots,m\}\),
set
\[
  Z_j(S) := \sum_{i\in S} W_j(F_i)\subseteq S^j V,\quad
  z_j(S) := \dim_K Z_j(S),\quad
  c_j(S) := \dim_K\!\big(Z_j(S)\cap\PPc_j\big),
\]
and \(k_j(S):=z_j(S)-c_j(S)\), with joint annihilator
\(I(S):=\bigcap_{i\in S}\Ann(F_i)=Z_\bullet(S)^\perp\subseteq D\). Along an
ordering \(1,\dots,m\) with forward prefix \(S_{i-1}=\{1,\dots,i-1\}\) and
reverse suffix \(S_i^{\mathrm{rev}}:=\{i+1,\dots,m\}\), define the forward and
reverse incremental subspaces in \(A_i\) by
\[
  V_i = V_i^\to := \pi_i\big(I(S_{i-1})\big),\qquad
  N_i = N_i^\to := \pi_i\big(I(S_{i-1})\cap\Ann(P_n)\big),\qquad
  J_i := \pi_i(\JJ),
\]
\[
  V_i^\leftarrow := \pi_i\big(I(S_i^{\mathrm{rev}})\big),\qquad
  N_i^\leftarrow := \pi_i\big(I(S_i^{\mathrm{rev}})\cap\Ann(P_n)\big),
\]
with degree-\(j\) dimensions \(v_{ij}=v_{ij}^\to:=\dim_K V_{ij}^\to\),
\(b_{ij}=b_{ij}^\to:=\dim_K N_{ij}^\to\), \(v_{ij}^\leftarrow:=\dim_K V_{ij}^\leftarrow\),
and \(b_{ij}^\leftarrow:=\dim_K N_{ij}^\leftarrow\).
On any exact decomposition over \(K\), four properties hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{True-quotient increments.} By duality between subspaces of
  \(S^j V\) and annihilators in \(D_j\),
  \[
    v_{ij} = v_{ij}^\to = \Delta_i z_j = \dim_K\big(I(S_{i-1})_j/I(S_i)_j\big)
    = \dim_K V_{ij},
  \]
  and similarly \(b_{ij}=b_{ij}^\to=\Delta_i k_j=\dim_K N_{ij}\) (using
  \((Z_j(S)+\PPc_j)^\perp=I(S)_j\cap\Ann(P_n)_j\)) and
  \(a_{ij}:=\Delta_i c_j=v_{ij}-b_{ij}=\dim_K(V_{ij}/N_{ij})\ge 0\); reversing
  the ordering gives \(v_{ij}^\leftarrow=z_j(\{i,\dots,m\})-z_j(S_i^{\mathrm{rev}})\)
  and \(b_{ij}^\leftarrow=k_j(\{i,\dots,m\})-k_j(S_i^{\mathrm{rev}})\).
  \item \emph{Cross-degree ideal multiplication.} Because
  \(\JJ\subseteq\Ann(P_n)\) and \(I(S_{i-1})\) is an ideal in \(D\),
  \(\JJ\cdot I(S_{i-1})\subseteq I(S_{i-1})\cap\Ann(P_n)\), projecting in
  \(A_i\) to
  \begin{equation}\label{eq:crossmult}
    J_i V_{ij} \subseteq N_{i,j+2} \qquad (0\le j\le n-2).
  \end{equation}
  \item \emph{Forward--reverse exact-weight orthogonality.} If
  \(f\in I(S_{i-1})_j\) annihilates all earlier summands and
  \(g\in I(S_i^{\mathrm{rev}})_{n-j}\cap\Ann(P_n)_{n-j}\) annihilates all
  later summands and \(P_n\), then \(0=(fg)(P_n)=\lambda_i(fg)(F_i)\), so
  \(V_{ij}^\to\) and \(N_{i,n-j}^\leftarrow\) are orthogonal under the
  nondegenerate pairing on \(A_i\), giving
  \begin{equation}\label{eq:revorth}
    v_{ij}^\to + b_{i,n-j}^\leftarrow \le H_{ij}.
  \end{equation}
  \item \emph{Whole-table central capacity.} Let
  \(\Pi_r:D_r\to\bigoplus_{i=1}^m A_{ir}\) and
  \(\Pi_h:D_h\to\bigoplus_{i=1}^m A_{ih}\) be the joint projections, of ranks
  \(z_r(\{1,\dots,m\})\) and \(z_h(\{1,\dots,m\})\). The \(\lambda_i\)-weighted
  pairing \(\Phi\) on \(\bigoplus_{i=1}^m A_{ir}\times\bigoplus_{i=1}^m A_{ih}\)
  is nondegenerate on a space of dimension \(H_*:=\sum_{i=1}^m H_{ir}\), and
  its pullback \(\Pi_h^*\circ\Phi\circ\Pi_r\) equals the rank-\(C^2\)
  catalecticant pairing of \(P_n\). By Sylvester's rank inequality,
  \(C^2\ge z_r+z_h-H_*\), i.e.,
  \begin{equation}\label{eq:centralslack}
    D_* := \sum_{i=1}^m H_{ir} + C^2 - z_r(\{1,\dots,m\}) - z_h(\{1,\dots,m\}) \ge 0.
  \end{equation}
\end{enumerate}

Pass now to a border family over a discrete valuation ring \((\OO,(t))\) with
fraction field \(L\) and characteristic-zero residue field \(\kappa=\OO/(t)\),
where \(Q(t)=\sum_{i=1}^m\lambda_i(t)F_i(t)\in S^n V_{\OO}\) satisfies
\(Q(0)=P_n\) while individual weights \(\lambda_i(t)\in L^\times\) may carry
poles. Define the \emph{batchwise Grassmann saturation}
\[
  Z_j^\flat(S) := \big(Z_j^L(S)\cap S^j V_{\OO}\big)\bmod t \subseteq S^j V_\kappa,
\]
with \(z_j^\flat(S)=\dim_\kappa Z_j^\flat(S)=z_j^L(S)\),
\(c_j^\flat(S):=\dim_\kappa(Z_j^\flat(S)\cap\PPc_j^\kappa)\), and
\(k_j^\flat(S):=z_j^\flat(S)-c_j^\flat(S)\). Along any ordering
\(1,\dots,m\), the corresponding forward and reverse flat increments are
\(v_{ij}^{\to,\flat}:=z_j^\flat(S_i)-z_j^\flat(S_{i-1})=v_{ij}^\to\),
\(b_{ij}^{\to,\flat}:=k_j^\flat(S_i)-k_j^\flat(S_{i-1})\), and
\(b_{ij}^{\leftarrow,\flat}:=k_j^\flat(\{i,\dots,m\})-k_j^\flat(S_i^{\mathrm{rev}})\).

\begin{theorem}[Exact Smith-factor jump formula]\label{thm:smith}
Let \((\OO,(t))\) be a discrete valuation ring with fraction field \(L\) and
characteristic-zero residue field \(\kappa\), and let \(S\) be any batch of
products over \(L\). Let \(\tau_j(S)\ge 0\) be the number of nonzero non-unit
invariant factors (divisible by \(t\)) in the Smith normal form of the
\(\OO\)-linear projection from the saturated free lattice
\(Z_j^L(S)\cap S^j V_{\OO}\) into the free quotient
\(S^j V_{\OO}/\PPc_j^{\OO}\). Then
\begin{equation}\label{eq:smithjump}
  c_j^\flat(S) = c_j^L(S) + \tau_j(S),\qquad
  k_j^\flat(S) = k_j^L(S) - \tau_j(S),
\end{equation}
and along any ordering \(1,\dots,m\) the increments satisfy
\begin{equation}\label{eq:smithinc}
  v_{ij}^\flat = v_{ij}^L,\qquad
  a_{ij}^\flat = a_{ij}^L + \Delta_i\tau_j,\qquad
  b_{ij}^\flat = b_{ij}^L - \Delta_i\tau_j,
\end{equation}
where \(\Delta_i\tau_j:=\tau_j(S_i)-\tau_j(S_{i-1})\). In particular, all
prefix increments \((a_{ij}^\flat,b_{ij}^\flat)\) coincide with their generic
values \((a_{ij}^L,b_{ij}^L)\) if and only if \(\tau_j(S_i)=0\) for every
prefix \(S_i\).
\end{theorem}

\begin{proof}
Because \(\PPc_j^{\OO}\) is spanned by subpermanents on disjoint monomial sets
with unit coefficients \(1\in\OO^\times\), \(S^j V_{\OO}/\PPc_j^{\OO}\) is a
free \(\OO\)-module. Putting
\(\psi:Z_j^L(S)\cap S^j V_{\OO}\to S^j V_{\OO}/\PPc_j^{\OO}\) into Smith normal
form over the PID \(\OO\) gives diagonal entries
\((1,\dots,1,t^{e_1},\dots,t^{e_\tau},0,\dots,0)\) with \(u\) units and
\(\tau=\tau_j(S)\) positive exponents \(e_q\ge 1\). Over \(L\),
\(\dim_L\ker(\psi\otimes L)=c_j^L(S)=z_j^L(S)-u-\tau\), so
\(k_j^L(S)=u+\tau\). Reducing modulo \(t\) kills the \(\tau\) entries
\(t^{e_q}\), so \(\dim_\kappa\ker(\psi\otimes\kappa)=c_j^\flat(S)=z_j^L(S)-u=c_j^L(S)+\tau_j(S)\),
giving~\eqref{eq:smithjump}. Taking first differences along
\(S_{i-1}\subset S_i\) gives~\eqref{eq:smithinc}, and telescoping from
\(\tau_j(\varnothing)=0\) yields the final equivalence.
\end{proof}

\subsection{Explicit breakdown of flat-limit transfer: Curve~A and Curve~B}

Define dyadic row weights \(w_0:=0\) and \(w_i:=2^{i-1}\) for \(1\le i\le n-1\),
with total weight \(W:=\sum_{i=1}^{n-1}w_i=G_n-1\). Identify each subset
\(A\subseteq\{1,\dots,n-1\}\) with its binary integer mask
\(a=\sum_{i\in A}2^{i-1}\in\{0,\dots,G_n-1\}\).
\begin{itemize}
  \item \emph{Curve~A} (\(n\ge 3\)): for each \(A\subseteq\{1,\dots,n-1\}\),
  set
  \begin{equation}\label{eq:curveA}
    L_{Ac}(t) := x_{0c} + \sum_{i=1}^{n-1}(-1)^{\one_{i\in A}} t^{w_i}x_{ic},
    \quad F_A(t) := \prod_{c=0}^{n-1}L_{Ac}(t),\quad
    \lambda_A(t) := \frac{(-1)^{|A|}}{G_n\,t^W}.
  \end{equation}
  \item \emph{Curve~B} (\(n\ge 4\)): keep \(\lambda_A(t)\) as in
  \eqref{eq:curveA} and perturb each linear factor at order \(t^{G_n}\) by
  \begin{equation}
    \widetilde{L}_{Ac}(t) := L_{Ac}(t)
    + t^{G_n}\sum_{i=0}^{n-1} 2^{a\cdot i\,n^c}\,x_{ic},
    \qquad \widetilde{F}_A(t) := \prod_{c=0}^{n-1}\widetilde{L}_{Ac}(t).
  \end{equation}
\end{itemize}

\begin{theorem}[Explicit breakdown of flat-limit transfer via Curve~A and Curve~B]\label{thm:curves}
Let \(K\) be a field of characteristic zero.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Curve~A (generic identity with pole collision and incremental collapse).}
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item For every \(n\ge 3\), \(\sum_A\lambda_A(t)F_A(t)=P_n\) identically
    over \(K((t))\), every \(F_A(t)\) has \(n\) linearly independent factors
    and \(\dim_{K((t))}W_2(F_A)=C_2\), yet at \(t=0\) every unscaled product
    collapses to \(F_A(0)=\prod_{c=0}^{n-1}x_{0c}\), shrinking the
    \((n-1)\)-th derivative span \(\sum_A W_1(F_A(0))\) to dimension
    \(n<n^2\).
    \item Under batchwise flat saturation, for \(n=3\) the function
    \(S\mapsto k_j^\flat(S)\) is submodular on every layer \(0\le j\le 3\);
    starting at \(n=4\) (already at layer \(j=3\)), \(S\mapsto k_j^\flat(S)\)
    violates submodularity for every \(n\ge 4\).
    \item For every \(n\ge 5\) and every \(1\le j\le n-4\), an order-ideal
    prefix of Curve~A yields \(v_{yj}^\flat=C_j\) while \(b_{y,j+2}^\flat=0\),
    which is incompatible with any true-quotient realization of~\eqref{eq:crossmult}
    (since \(\partial_{0c}\partial_{0d}\in\JJ\) multiplies \(A_{yj}\)
    nontrivially into \(A_{y,j+2}\)).
    \item On the central layers \((r,h)\) for every \(n\ge 5\), ordering
    Curve~A by the odd and even intersection cosets of
    \(M_0=\{1,\dots,2h-2\}\) yields a summand \(y\) with
    \(v_{yr}^\to + b_{yh}^{\leftarrow,\flat} = 2C > C = H_{yr}\), violating
    the flat counterpart of~\eqref{eq:revorth}. (On non-central layers,
    analogous failures already occur at \(n=4\), e.g.\ with mask prefix
    \(\{0,1,2\}\), \(y=7\), and suffix \(\{3,4,5,6\}\), giving
    \(v_{y,1}^\to=4\) and \(b_{y,3}^{\leftarrow,\flat}=4\) while
    \(b_{y,3}^{\to,\flat}=0\).)
  \end{enumerate}
  \item \emph{Curve~B (regular border approximation violating central capacity for \(n\ge 4\)).}
  For every \(n\ge 4\), \(\widetilde{Q}(t):=\sum_A\lambda_A(t)\widetilde{F}_A(t)\)
  lies in \(K[t][X]\) with \(\widetilde{Q}(0)=P_n\), while in both central
  layers \(j\in\{r,h\}\) the capacity inequality \(n^j\ge 2^{n-1}\) holds
  (failing only at \(n=3\), where \(3^1<4\)), forcing generic independence and
  full saturated rank \(z_r^\flat=G_n C_r\) and \(z_h^\flat=G_n C_h\).
  Substituting these values into~\eqref{eq:centralslack} gives
  \begin{equation}
    D_*^\flat = C(C - G_n) < 0 \qquad (\forall n\ge 4),
  \end{equation}
  taking values \(-12,-60,-1015,-65520,-259644,-1038576\) at
  \(n=4,5,7,10,11,12\).
\end{enumerate}
\end{theorem}

\begin{proof}
In Curve~A, expanding \(\sum_A\lambda_A(t)F_A(t)\) gives zero on
non-column-transversal monomials; on a column-transversal monomial with row
multiplicities \((p_0,\dots,p_{n-1})\) (\(\sum p_i=n\)), character averaging
over \(A\) vanishes unless every \(p_1,\dots,p_{n-1}\) is odd, forcing
\(p_0=\dots=p_{n-1}=1\) and \(t\)-exponent \(\sum_{i=1}^{n-1}w_i-W=0\). Thus
\(\sum_A\lambda_A(t)F_A(t)=P_n\), while setting \(t=0\) leaves
\(F_A(0)=\prod_{c=0}^{n-1}x_{0c}\) with \(\dim W_1(F_A(0))=n\), proving~(1)(a).

To compute \(Z_j^\flat(S)\) on Curve~A, fix any \(j\)-column subset; each
\(F_A(t)\) contributes the \(j\)-fold subproduct
\(\sum_{|T|\le j}(-1)^{|A\cap T|}t^{w(T)}p_{T,j}(t)\), where
\(T\subseteq\{1,\dots,n-1\}\) is the set of positive rows occurring an odd
number of times, the binary weights \(w(T)=\sum_{i\in T}2^{i-1}\) are pairwise
distinct, and \(p_{T,j}(0)\in\PPc_j\) if and only if \(|T|\ge j-1\) (otherwise
every monomial repeats row \(0\) at least twice). Echelonizing the sign matrix
\(((-1)^{|A\cap T|})_{A\in S,\,|T|\le j}\) in increasing order of \(w(T)\) and
dividing each row by its leading \(t^{w(T)}\) shows that \(z_j^\flat(S)/C_j\)
counts pivot masks \(T\), while \(c_j^\flat(S)/C_j\) counts pivot masks with
\(|T|\ge j-1\). By boolean M\"obius inversion (triangular change of basis to
indicator columns \(\one_{T\subseteq A}\) with diagonal \((-2)^{|T|}\)), the
pivot masks in degree \(\le j\) of any downward-closed family (downset) \(S\)
are precisely \(\{T\in S:|T|\le j\}\).

For~(1)(b), check \(n=3\) directly on \(\{1,2\}\): at \(j\in\{0,1\}\) every
mask is target so \(k_j^\flat\equiv 0\); at \(j=2\) the sole non-target mask is
\(\varnothing\) (smallest weight \(0\)), so \(k_2^\flat(S)=C_2\one_{S\neq\varnothing}\)
is submodular; at \(j=3\) the sole target mask is \(\{1,2\}\) (largest weight
\(3\)), so \(k_3^\flat(S)=C_3\min(\rk(S),3)\) is a truncated matroid rank
function and therefore submodular. For any \(n\ge 4\), take layer \(j=3\) with
minimal forbidden masks \(B_1=\{3\}\) (non-target, \(|B_1|=1<2\), weight
\(w(B_1)=4\)) and \(B_2=\{1,2\}\) (target, \(|B_2|=2\ge 2\), weight
\(w(B_2)=3<4\)). Let \(S_{\mathrm{small}}\) be the downset avoiding both
\(B_1,B_2\), let \(S_{\mathrm{large}}\supset S_{\mathrm{small}}\) be the
downset avoiding only \(B_1\), and let \(y=\{1,\dots,n-1\}\). On
\(S_{\mathrm{small}}\), appending \(y\) pivots on the smallest missing mask
\(B_2\) (target), giving \(\Delta_y k_3^\flat(S_{\mathrm{small}})=0\); on
\(S_{\mathrm{large}}\), \(B_2\) is already present, so appending \(y\) pivots
on \(B_1\) (non-target), giving
\(\Delta_y k_3^\flat(S_{\mathrm{large}})=C_3>0\), strictly violating
submodularity.

For~(1)(c), fix \(n\ge 5\) and \(1\le j\le n-4\), and take two incomparable
masks: \(B_1\) of size \(j\) containing the top element \(n-1\) (so
\(w(B_1)\ge 2^{n-2}\)), and \(B_2=\{1,\dots,j+2\}\) of size \(j+2\le n-2\) (so
\(w(B_2)=2^{j+2}-1<2^{n-2}\le w(B_1)\)). Let \(S_{\mathrm{small}}\) be the
downset avoiding \(B_1\) and \(B_2\), and append \(y=\{1,\dots,n-1\}\). In
layer \(j\), \(B_1\) is the unique missing mask of size \(\le j\) (target,
\(|B_1|=j\ge j-1\)), so \(v_{yj}^\flat=C_j\). In layer \(j+2\), the
smallest-weight missing mask is \(B_2\) (target, \(|B_2|=j+2\ge(j+2)-1\)), so
\(a_{y,j+2}^\flat=C_{j+2}\) and \(b_{y,j+2}^\flat=0\). No compatible
true-quotient realization of~\eqref{eq:crossmult} can achieve
\(\dim V_{yj}=C_j=\dim A_{yj}\) alongside \(\dim N_{y,j+2}=0\): choosing two
distinct columns \(c\neq d\) and \(j\) further distinct columns
\(c_1,\dots,c_j\) (available since \(j+2\le n-2\)), the same-row derivative
\(\partial_{0c}\partial_{0d}\in\JJ_2\) multiplied by
\(\partial_{0c_1}\cdots\partial_{0c_j}\in D_j\) does not annihilate \(F_y\)
(either over \(L\) or at \(t=0\)), witnessing \(J_y A_{yj}\neq 0\) in
\(A_{y,j+2}\).

For~(1)(d), fix \(n\ge 5\) and let \(M_0=\{1,\dots,2h-2\}\subseteq\{1,\dots,n-1\}\),
which has even size \(2h-2\ge 4\). Partition \(\{0,1\}^{n-1}\) into the odd
coset \(S_{\mathrm{odd}}=\{A:|A\cap M_0|\text{ odd}\}\) and even coset
\(S_{\mathrm{even}}=\{A:|A\cap M_0|\text{ even}\}\), each of size
\(2^{n-2}\). Fix \(y\in S_{\mathrm{odd}}\) and order the \(G_n\) summands as
\(S_{\mathrm{odd}}\setminus\{y\}\), followed by \(y\), followed by
\(S_{\mathrm{even}}\). On \(S_{\mathrm{odd}}\), columns \(T\) and
\(T\triangle M_0\) are negatives of each other; counting equivalence classes of
masks of size \(\le r\) shows that all \(2^{n-2}\) rows of \(S_{\mathrm{odd}}\)
are linearly independent in layer \(r\) (for odd \(n=2k+1\),
\(\sum_{i<k}\binom{2k}{i}+\frac{1}{2}\binom{2k}{k}=2^{2k-1}=2^{n-2}\); for even
\(n=2k\), both \(n-1\notin T\) and \(n-1\in T\) yield all \(2^{2k-3}\) classes
of \(M_0\), totaling \(2^{n-2}\)). Hence \(v_{yr}^\to=C_r=C\). On the reverse
suffix \(S_{\mathrm{even}}\), the sole linear relations among columns are
\(\mathrm{col}(T\triangle M_0)=\mathrm{col}(T)\). Among masks \(U\subseteq M_0\)
with \(|U|\le h\), \(|U\triangle M_0|\le h\), and \(w(U\triangle M_0)<w(U)\),
the minimum-weight mask is \(U_{\min}=\{1,\dots,h-3,2h-2\}\), which has size
\(h-2<h-1\) (non-target in layer \(h\); note \(h\ge 3\) uses \(n\ge 5\)).
Appending \(y\in S_{\mathrm{odd}}\) to \(S_{\mathrm{even}}\) breaks the
relation \(\mathrm{col}(U_{\min}\triangle M_0)=\mathrm{col}(U_{\min})\) at
the smallest dependent mask \(U_{\min}\), giving \(b_{yh}^{\leftarrow,\flat}=C_h=C\)
and therefore \(v_{yr}^\to+b_{yh}^{\leftarrow,\flat}=2C>C=H_{yr}\).

For~(2) (Curve~B, \(n\ge 4\)), every term of \(\widetilde{F}_A(t)-F_A(t)\)
carries a factor \(t^{G_n}\), while \(\lambda_A(t)\) has pole \(t^{-(G_n-1)}\);
hence \(\widetilde{Q}(t)-P_n\in t\,K[t][X]\) and \(\widetilde{Q}(0)=P_n\).
(Note that setting \(t=0\) still collapses all unscaled products onto
\(\prod_c x_{0c}\), so the perturbation leaves the unscaled specialization
unchanged while altering the saturated Grassmann limit.) At \(n=4\),
\(4^2=16\ge 8=G_4\), and induction gives \(n^r\ge 2^{n-1}\) for all \(n\ge 4\).
Thus on any fixed \(j\)-column block (\(j\in\{r,h\}\)), there exist \(G_n\)
distinct column-transversal monomials whose base-\(n\) encodings
\(e(u)=\sum_c i_c n^c\) are pairwise distinct nonnegative integers. The top-degree
\(t^{j G_n}\) coefficient matrix of the \(G_n\) subproducts on those monomials
is the Vandermonde matrix \(((2^{e(u)})^a)_{0\le a<G_n}\), which is nonsingular
over \(K\). This proves both generic linear independence of the \(G_n\)
subproducts over \(K((t))\) and full saturated rank \(z_r^\flat=G_n C\),
\(z_h^\flat=G_n C\) in the special fiber, yielding
\(D_*^\flat=G_n C+C^2-2G_n C=C(C-G_n)<0\).
\end{proof}

\section{Verification Scope and Open Problems}\label{sec:verification}

This manuscript is written as a self-contained mathematical argument.
Independently, the main algebraic, combinatorial, and valuation-theoretic cores
have been formally verified in Lean~4 (standalone verification archives and
reproduction instructions are distributed separately from this manuscript). To
keep the verification boundary exact:
\begin{itemize}
  \item \emph{Verified in Lean~4.} The accompanying Lean~4 archive
  (\(52\) files) verifies:
  (i)~Glynn's \(2^{n-1}\) upper bound (entering Theorem~\ref{thm:closed}(2))
  and the general free-endpoint bandwidth bound of Theorem~\ref{thm:bandwidth}
  for all \(a+3\le n\) (including \(n=11\) values \(672,792,912\) and
  \(a=o(\sqrt{n})\) decay); (ii)~Lemma~\ref{lem:cubic} unconditionally for all
  \(n\ge 3\) via an independent algebraic polarization proof, together with
  Theorem~\ref{thm:gradient} (arbitrary truncation order \(b\), secant-cone
  vanishing, and unconditional \(4^m\)-block / \(3m\)-degree bounds for
  \(n\ge 3\)), Remark~\ref{rem:named-slot}, and Example~\ref{ex:sharp-n3m1};
  and (iii)~Theorem~\ref{thm:smith} together with
  Theorem~\ref{thm:curves}(1)(a), (1)(b) (flat-quotient non-submodularity over
  \(K((t))\) for all \(n\ge 4\)), and~(2) (Curve~B saturated rank and
  \(D_*^\flat<0\) for all \(n\ge 4\)). For Theorem~\ref{thm:equiv}(2) and
  Theorem~\ref{thm:young}, the deep-diagram pruning reductions, Weyl dimension
  ratios, and quadratic box budgets are formalized conditionally on the ambient
  representation-theoretic realizations.
  \item \emph{Standalone exact-rational script.} The finite full-rank matrix
  eliminations in the paper proof of Lemma~\ref{lem:cubic} (\(220\times 1000\)
  across \(55\) multidegree blocks and \(1000\times 2160\)) are independently
  reproduced in exact rational arithmetic over \(\QQ\) (zero floating-point
  operations) by the companion script \texttt{verify\_paper4\_matrices.py}.
  \item \emph{Outside Lean~4 scope.} Theorem~\ref{thm:closed}'s column
  embedding~\(\Theta\), closed-method transfer, and Han's external border
  Waring equality \(\bwr(m_n)=2^{n-1}\); Theorem~\ref{thm:equiv}(1)'s
  seven-class supremum equality; the Gaussian critical-scale limit of
  Theorem~\ref{thm:bandwidth} (\(a/\sqrt{n}\to c>0\)); the ambient
  \(\mathrm{GL}\)-module Cauchy/Pieri constructions in
  Theorem~\ref{thm:equiv}(2) and Theorem~\ref{thm:young}; the remaining clauses
  of Theorem~\ref{thm:curves} (\(n=3\) submodularity, cross-degree
  collapse~(1)(c), and reverse orthogonality~(1)(d));
  Propositions~\ref{prop:koszulbridge} and~\ref{prop:cellbridge} in
  Appendix~\ref{app:witnesses}; and the English exposition remain proved
  mathematically above (or cited externally) outside Lean~4.
\end{itemize}

\paragraph{Open problems.}
Three natural questions remain open at the boundary of our results:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Unrestricted linear flattenings.} Does there exist a linear map
  \(M:S^n V\to\Hom_K(E_1,E_2)\) (within the free-endpoint band model,
  necessarily of bandwidth \(a\ge n-2\); or, within common-twist Young
  flattenings for \(n\ge 128\), violating \(h_{\mathrm{box}}\le n^2/1024\))
  whose rank quotient satisfies \(Q(M)>2^{n-1}-1\) for \(n\ge 6\)?
  \item \emph{Higher-degree single-product equations.} For \(n\ge 4\), what is
  the minimal degree \(d_*(n)\ge 4\) of a nonzero homogeneous equation
  vanishing on \(\mathrm{Ch}_1^0(V)\), and can degree-\(d\) secant equations
  with \(d>3m\) (at \(m=2^{n-1}-1\)) separate \(P_n\) from \(\mathrm{Ch}_m\)
  for \(n\ge 6\)?
  \item \emph{Border versus exact Chow rank for \(n\ge 6\).} Does
  \(\bchow(P_n)=\br(T_n)=2^{n-1}\) continue to hold for \(n\ge 6\), or does
  a genuine separation between border and exact Chow rank appear at an
  intermediate order?
\end{enumerate}

\appendix

\section{Explicit Coupled Flattening Witnesses}\label{app:witnesses}

To calibrate Theorems~\ref{thm:bandwidth} and~\ref{thm:young}, we record two
explicit coupled flattenings of bandwidth \(a=1\) and \(a=2\) whose exact ranks
can be computed in closed form.

\subsection{Higher shared-output Koszul bridge surpassing \texorpdfstring{\(U_1(n)\)}{U1(n)}}

For \(n\ge 4\), define the central-layer unprojected one-sided Koszul benchmark
\(U_1(n):=\frac{C^2 N}{CN-C_{r+1}-C_{h+1}}=C(1+2n^{-2}+O(n^{-3}))\). Any
direct sum of central-layer degree-\(1\) exterior differentials
\(W_j(F)\otimes V\to W_{j-1}(F)\otimes\Lambda^2 V\) (\(j\in\{r,h\}\)) and
central catalecticant identity blocks has rank quotient strictly below
\(U_1(n)\) (each block achieves at most \((C^2 N-C_{j+1}^2)/(CN-C_{j+1})<U_1(n)\)
or \(C<U_1(n)\) on the common generic independent-product locus; higher
exterior degrees \(p>1\) on the full ambient space \(V\) can exceed \(U_1(n)\)
while remaining bounded by the bandwidth-\(1\) ceiling \(U(n,1)\) of
Theorem~\ref{thm:bandwidth}). Let
\(E=K^n\) with basis \(e_0,\dots,e_{n-1}\), set \(p:=\min(3,h)\) and
\(w:=n(n-1)\), and define on \(W_s(F)\otimes\Lambda^\bullet E\) the diagonal
Koszul differential
\(\partial^\Delta(f\otimes b):=\sum_{i=0}^{n-1}\partial_{ii}f\otimes(e_i\wedge b)\)
and the off-diagonal shift \(H_{ab}(f\otimes b):=\partial_{ab}f\otimes b\)
(\(a\neq b\)). Catalyzing all inputs at degree \(h=\lceil n/2\rceil\), consider
the shared-output bandwidth-\(1\) operator sending
\((u,(v_{ab})_{a\neq b})\in(W_h(F)\otimes\Lambda^p E)\oplus\bigoplus_{a\neq b}(W_h(F)\otimes\Lambda^{p-1}E)\)
to
\begin{equation}\label{eq:koszulbridge}
  \Big(\partial^\Delta_p u,\ \big(H_{ab}u+\partial^\Delta_{p-1}v_{ab}\big)_{a\neq b}\Big)
  \in \big(W_{h-1}(F)\otimes\Lambda^{p+1}E\big)\oplus
  \bigoplus_{a\neq b}\big(W_{h-1}(F)\otimes\Lambda^p E\big).
\end{equation}

\begin{proposition}[Higher shared-output Koszul bridge]\label{prop:koszulbridge}
For the bandwidth-\(1\) operator~\eqref{eq:koszulbridge} with \(n\ge 4\):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Set \(H_1(s,q):=C_s\one_{s=q}\) and
  \[
    H_2(s,q) := \sum_{u=0}^{\min(s,n-s)}
    \binom{n}{u}\binom{n-u}{u}\binom{n-2u}{s-u}\binom{2u}{q-s+u},
  \]
  define \(D_z(s,q):=C_s^z\binom{n}{q}-H_z(s,q)-D_z(s+1,q-1)\) recursively for
  \(z\in\{1,2\}\) (with \(D_z=0\) when \(q<0\) or \(s>n\)), and put
  \(L_1:=0\), \(L_2:=H_2(h,p)-2C\one_{2h=n,\,p=h}\). Then
  \[
    R(M) = D_1(h,p) + w\,D_1(h,p-1),\qquad
    d(M) = D_2(h,p) + w\,D_2(h,p-1) + L_2.
  \]
  \item For all odd \(n\ge 9\) and all even \(n\ge 14\), one has
  \[
    C < U_1(n) < Q(M) \le C\left(1 + \frac{32}{n^2}\right)
  \]
  (for example, \((R,d)=(282{,}627,\,37{,}037{,}007)\) at \(n=9\),
  \((2{,}473{,}790,\,1{,}185{,}226{,}460)\) at \(n=11\), and
  \((50{,}556{,}506,\,175{,}651{,}536{,}060)\) at \(n=14\)).
  Theorem~\ref{thm:equiv} transports \(Q(M)>U_1(n)\) into
  \(\CCc_{\mathrm{poly}\text{-}GL}\), while \(Q(M)\le U(n,1)\le 2^{n-1}-1\)
  by Theorem~\ref{thm:bandwidth}.
\end{enumerate}
\end{proposition}

\begin{proof}
Reading \(\partial^\Delta_p u\) first and passing to its kernel shows that the
rank of~\eqref{eq:koszulbridge} equals the rank of \(\partial^\Delta_p\) on
\(W_h\otimes\Lambda^p E\), plus \(w\) copies of the rank of
\(\partial^\Delta_{p-1}\) on \(W_h\otimes\Lambda^{p-1}E\), plus the connecting
bridge rank of
\[
  (H_{ab}) : \ker\partial^\Delta_p \longrightarrow
  \bigoplus_{a\neq b}\mathrm{coker}\big(\partial^\Delta_{p-1}|_{W_h\otimes\Lambda^{p-1}E}\big).
\]
On a generic product \(F=\prod_s v_s\) whose diagonal projections form a basis
of \(E\), each off-diagonal derivative on \(W_\bullet(F)\) is contraction with
a functional \(\phi_{ab}\in E^*\) satisfying the Cartan homotopy identity
\(H_{ab}=\iota_{\phi_{ab}}\partial^\Delta+\partial^\Delta\iota_{\phi_{ab}}\),
so \(H_{ab}(\ker\partial^\Delta_p)\subseteq\im\partial^\Delta_{p-1}\) and
\(L_1=0\). On \(P_n\), fixing the symmetric difference
\((I\setminus J,J\setminus I)\) decomposes \(\partial^\Delta\) into simplex
Koszul complexes whose homology is spanned by triples \((I,J,T)\) with
\(I\cap J\subseteq T\subseteq I\cup J\), yielding \(H_2(s,q)\) and the
recursion for \(D_z(s,q)\). Applying \(H_{ab}\) maps a homology class to a
non-exact cycle in \(\mathrm{coker}\,\partial^\Delta_{p-1}\) with disjoint
joint support whenever \(a\in(I\cap J)\cup((I\setminus J)\setminus T)\) and
\(b\in(I\cap J)\cup((J\setminus I)\setminus T)\) with \(a\neq b\), which fails
only when \(2h=n,p=h,I\cap J=\varnothing\), and \(T\in\{I,J\}\) (subtracting
\(2C\)), proving~(1).

For~(2), write \(n=2m+e\) (\(e\in\{0,1\}\), \(h=m+e\), \(m\ge 4\), \(p=3\)),
and set \(S_0=(h+1)(h+2)(h+3)\) and \(F_0=m(h+2)(h+3)\). Unrolling the four
steps of \(D_z(h,3)\) and \(D_z(h,2)\) expresses
\(R(M)=C\cdot\mathcal{M}_1/(6S_0)\) and
\(d(M)=C^2\cdot\mathcal{M}_2/(6S_0^2)-C\cdot\mathcal{L}_0/(6S_0)\) in terms of
explicit polynomials:
\begin{align*}
  \mathcal{M}_z(m,e)
  &:= S_0^z(w(n-2)+3w^2) - F_0^z(3w+6wn) \\
  &\quad + \big(m(m-1)(h+3)\big)^z(6n+6w) - 6\big(m(m-1)(m-2)\big)^z, \\
  \mathcal{L}_0(m,e)
  &:= (1-e)\Big(S_0 w\big(3w+6m^2(n-2)+\tfrac{3}{2}m^2(m-1)^2\big)-3F_0 m(m+1)\Big) \\
  &\quad + e\,S_0 w\big(12mh+3mh(h-1)\big),
\end{align*}
with uncoupled denominator \(B_0(m,e):=n^2 S_0-(2-e)F_0-e S_0\) and gain
\(G_0(m,e):=B_0\mathcal{M}_2-n^2\mathcal{M}_1 S_0^2\). Writing
\(C(m,e):=\binom{2m+e}{m}\), for \(m\ge b\ge 4\) induction using
\(C(m+1,e)\ge 3C(m,e)\) and \((m+1)^4\le 3m^4\) gives
\(b^4 C(m,e)\ge C(b,e)m^4\). Hence (noting directly that \(B_0(m,e)>0\) and \(G_0(m,e)>0\) for all \(m\ge 4\)) \(Q(M)>U_1(n)\) follows from positivity of
\(C(b,e)m^4 G_0(m,e)-b^4 B_0(m,e)\mathcal{L}_0(m,e)S_0\), which expands in
nonnegative powers of \(x=m-b\ge 0\) with strictly positive integer
coefficients at \((e,b,C(b,e))=(1,4,126)\) (all odd \(n\ge 9\)) and
\((0,7,3432)\) (all even \(n\ge 14\)), as verified directly by expansion. Similarly, verifying positivity of
\((n^2+32)S_0\mathcal{M}_1-n^2\mathcal{M}_2>0\) and \(\mathcal{L}_0>0\) via
their nonnegative-coefficient expansions in \(x=m-b\ge 0\) yields the upper
bound \(Q(M)\le C(1+32/n^2)\).
\end{proof}

\subsection{Cell-bridged two-sided exterior flattening}

Fix \(n\ge 4\), \(p_0:=x_{01}\in V\), and \(f_0:=x_{00}^*\in V^*\) (so
\(f_0(p_0)=0\)), and consider the single-window bandwidth-\(2\) operator with
free degrees \((r-1,h-1)\), auxiliary spaces \(A_{r-1}=V\otimes\Lambda^2 V^*\),
\(B'_{h-1}=\Lambda^2 V\otimes V^*\), and quadratic symbol
\begin{equation}\label{eq:cellbridge}
  L(v)(u\otimes b) := (v\wedge u)\otimes b(v,-) + f_0(u)\,b(v,p_0)\,(v\wedge p_0)\otimes f_0.
\end{equation}

\begin{proposition}[Exact ranks of cell-bridged two-sided exterior flattenings]\label{prop:cellbridge}
For every \(n\ge 4\), the bandwidth-\(2\) operator defined by~\eqref{eq:cellbridge}
has exact ranks
\begin{equation}\label{eq:cellranks}
  R(M) = C N^2 - N(C_{r+1}+C_{h+1}) + C + C_{h+1},\qquad
  d(M) = C^2 N^2 - N(C_{r+1}^2+C_{h+1}^2) + C^2.
\end{equation}
In particular, \(Q(M)>C\) for all \(n\ge 4\) (giving \((R,d)=(1418,8740)\) and
\(Q=4370/709>6\) at \(n=4\); \((5890,59475)\) and \(Q=11895/1178>10\) at
\(n=5\); and \(\lceil Q\rceil=463\le U(11,2)=792\) at \(n=11\)). Note that the
cell bridge term increases \(R(M)\) by \(C_{h+1}\) while leaving \(d(M)\)
unchanged, so it slightly lowers \(Q(M)\) relative to the unbridged map while
providing an explicit non-equivariant bandwidth-\(2\) rank calibration.
\end{proposition}

\begin{proof}
Up to a nonzero polarization scalar, \(M(F)\) factors as
\(D_h\circ(\mathrm{Cat}_{r,h}(F)\otimes S)\circ D_r^*\), where
\(D_j:W_j(F)\otimes V\otimes V^*\to W_{j-1}(F)\otimes\Lambda^2 V\otimes V^*\)
sends \(a\otimes u\otimes\phi\mapsto\sum_g\partial_g a\otimes(x_g\wedge u)\otimes\phi\),
and \(S=\mathrm{id}+T\) on \(\End(V)\) with
\(T(\Phi)=f_0(\Phi p_0)\,p_0\otimes f_0\) satisfies \(T^2=0\) and
\(S^{-1}=\mathrm{id}-T\). Because \(j\in\{r,h\}\ge 2\) for \(n\ge 4\),
Euler's identity and support pruning on degree \(j+1\ge 3\) show that
\(\ker D_j=\nabla W_{j+1}(F)\otimes V^*\) has dimension \(N C_{j+1}^z\)
(\(z=1\) for an independent product, \(z=2\) for \(P_n\)). By bilinear duality
across the invertible middle pairing
\(D_{\mathrm{mid}}=\mathrm{Cat}_{r,h}(F)\otimes S\) (using the trace pairing
\(\langle u\otimes\phi,\,v\otimes\psi\rangle=\phi(v)\psi(u)\) on \(\End(V)\)),
the rank of the composite is
\[
  C^z N^2 - N(C_{r+1}^z+C_{h+1}^z)
  + \rk\big\langle\ker D_r,\,D_{\mathrm{mid}}^{-1}\ker D_h\big\rangle.
\]
Expanding the residual pairing on gradient basis elements of
\(\nabla W_{r+1}(F)\) and \(\nabla W_{h+1}(F)\) (indexed by \((r+1)\)- and
\((h+1)\)-element slot subsets for a generic product, and by pairs of
\((r+1)\)- and \((h+1)\)-element row/column subsets for \(P_n\), summing over
all admissible deleted cells \(x,y\)) yields
\[
  \sum_{x,y}\Big(\phi(y)\psi(x) - f_0(x)f_0(y)\phi(p_0)\psi(p_0)\Big)
  \langle\partial_x g_I,\,\partial_y g'_J\rangle_{\mathrm{Cat}^{-1}}.
\]
In the first term, exchanging the deleted cells \(x,y\) decouples the left and
right derivative factors, whose images \(\partial_x g_I\) and \(\partial_y g'_J\)
span \(W_r(F)\) and \(W_h(F)\) respectively; hence the first term pairs
\(W_r(F)\) against \(W_h(F)\) via \(\mathrm{Cat}_{r,h}^{-1}\) and has exact
rank \(C^z\). On \(P_n\), the two deleted cells in any nonzero matching
comparison lie in distinct rows (and distinct columns) and cannot both equal
\(x_{00}\), so \(f_0(x)f_0(y)=0\) identically, giving \(d(M)\). On the nonempty
Zariski open set of frames \((v_0,\dots,v_{n-1})\in V^n\) with
\(v_0,\dots,v_{n-1},p_0\) linearly independent (since \(N=n^2\ge 16>n+1\)) and
\(\prod_j f_0(v_j)\neq 0\), the second term points along \((p_0,p_0)\) outside
the slot span on both sides, splitting as a direct sum from the first term;
rescaling reduces its scalar matrix to the complement-disjointness (subset
inclusion) matrix from level \(r-1\) to level \(r+1\le n-(r-1)\), which has
full rank \(\binom{n}{r-1}=C_{h+1}\) by \(\mathfrak{sl}_2\) chain
injectivity. Zariski semicontinuity ensures no degenerate product exceeds this
open-set rank, establishing~\eqref{eq:cellranks}.
\end{proof}

\end{document}